%% file: main.tex
\documentclass[11pt,a4paper]{article}
\input{style}
\begin{document}
\fontsize{11}{14}\selectfont
\renewcommand{\thesection}{\Roman{section}}
\renewcommand{\thesubsection}{\Alph{subsection}}
\input{intro}
\input{results}
\input{background}
\input{mechanisms}
\input{transfer}
\input{isotropic}
\input{qubits}
\input{consequences}
\input{discussion}
\appendix
\renewcommand{\thesubsection}{\thesection.\arabic{subsection}}
\clearpage
\input{ybe}
\input{converse}
\input{pauli}
\input{xxz}
\input{xyz}
\input{bandwidth}
\input{references}
\end{document}

%% file: style.tex
\usepackage[a4paper,left=30mm,right=30mm,top=30mm,bottom=28mm,
            headheight=15pt,headsep=15pt,footskip=31pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amsthm,amssymb,mathrsfs,bm,graphicx,needspace}

\usepackage{fancyhdr,booktabs,enumitem,tabularx,cite,tikz}
\usepackage[unicode,hidelinks,bookmarksnumbered,bookmarksdepth=2]{hyperref}
\usepackage{bookmark}
\let\journalroman\rmfamily

\newcommand{\titlefirst}{characterizing quantum integrability}
\newcommand{\titlesecond}{via operator growth}
\hypersetup{pdftitle={\titlefirst\space\titlesecond},pdfauthor={},
  pdfsubject={Operator growth in quantum spin chains},pdflang=en}

\setlist{leftmargin=2.3em,topsep=2pt,itemsep=2pt,partopsep=0pt,parsep=0pt}
\fancypagestyle{plain}{\fancyhf{}\fancyfoot[R]{\journalroman\small\thepage}}

\makeatletter
\renewcommand\section{\@startsection{section}{1}{\z@}{-17pt}{8pt}{\normalfont\fontsize{12}{16}\selectfont\bfseries}}
\renewcommand\subsection{\@startsection{subsection}{2}{\z@}{-12pt}{5pt}{\normalfont\fontsize{11}{16}\selectfont\bfseries}}
\renewcommand\@seccntformat[1]{\csname the#1\endcsname.\enspace}
\makeatother

\newcommand{\openingtitle}{\thispagestyle{plain}\par\noindent
  {\journalroman\bfseries\fontsize{17}{21}\selectfont\titlefirst\space\titlesecond\par}\medskip}
\newcommand{\midtitle}[1]{\par\addvspace{6pt}\Needspace{4\baselineskip}\noindent{\bfseries #1}\par\nobreak}
\newcommand{\result}[1]{\par\addvspace{8pt}\Needspace{5\baselineskip}\noindent{\bfseries #1}\par\nobreak}
\newcommand{\keypoint}[1]{\textbf{#1}}
\newcommand{\bars}[1]{\par #1\par}
\newcommand{\note}[1]{\par #1\par}
\newcommand{\noskipsection}[1]{\Needspace{7\baselineskip}\section{#1}}

\colorlet{teal}{black}
\colorlet{navy}{black}
\colorlet{stone}{black!75}
\colorlet{soft}{black!15}
\colorlet{redink}{black}
\allowdisplaybreaks[1]
\newcommand{\Tr}{\operatorname{Tr}}\newcommand{\id}{\mathbf 1}

\newcommand{\ii}{\mathrm i}
\newcommand{\ad}{\operatorname{ad}}\newcommand{\Ad}{\operatorname{Ad}}
\newcommand{\tr}{\operatorname{tr}}

\newcommand{\rr}{\mathcal R}

\newcommand{\ket}[1]{|#1\rangle}
\newcommand{\bra}[1]{\langle #1|}
\newcommand{\mt}[3]{\langle #1|#2|#3\rangle}
\newcommand{\sh}{\mathsf s}

\newcommand{\bo}[1]{\mathcal B_{#1}}
\newcommand{\paul}{\bm{\sigma}}

\newcommand{\LL}{\mathsf L}
\newcommand{\RR}{\mathsf R}

\newcommand{\circmap}{\mathsf T}
\newcommand{\del}{\delta}

\newcommand{\kk}{\mathcal K}
\newcommand{\ck}[1]{\check{#1}}

\newcommand{\bg}{\mathfrak g}
\newcommand{\End}{\operatorname{End}}
\newcommand{\cl}{\mathcal C}
\newcommand{\Rr}{\mathscr R}

%% file: intro.tex
\openingtitle
\noindent\keypoint{Abstract}\quad We provide a new characterization of both integrability and nonintegrability in terms of operator growth in translation-invariant quantum spin chains with nearest-neighbor interactions. We quantify the growth of a local operator $O$ by \mbox{$M_n(O)=\|O^{(n)}(0)\|_2^{1/n}$}, where $\|\cdot\|_2$ denotes the normalized Hilbert--Schmidt norm at infinite temperature. We first prove that $M_n(O)=O(\sqrt n)$ for every local operator in any regular Yang--Baxter integrable system, including those of non-difference form. We then prove that $M_n(O)=\Theta(n/\log n)$ for every nontrivial single-site observable in all nonintegrable systems within two classes of spin chains, namely reflection-symmetric spin-$1/2$ chains and isotropic chains of arbitrary spin. We thus establish a sharp separation in operator growth between integrable and nonintegrable systems across broad classes of quantum spin chains. The resulting dichotomy coincides with the conventional characterizations of quantum integrability based on the Yang--Baxter equation and local conserved quantities.

\section{Introduction}\label{sec:intro}
Quantum integrability is primarily concerned with the mathematical structures that allow quantum many-body systems to be solved exactly. In one-dimensional quantum spin systems, a prominent example is provided by an $R$-matrix satisfying the Yang--Baxter equation~\cite{faddeev}. The distinction between integrable and nonintegrable systems, however, appears to have implications well beyond exact solvability.

A striking example concerns local conserved quantities. Integrable systems have long been known to possess infinitely many such quantities~\cite{structure}. Recently, the absence of nontrivial local conserved quantities was proved for every nonintegrable model in two classes of translation-invariant quantum spin chains with nearest-neighbor interactions, namely reflection-symmetric spin-$1/2$ chains and isotropic chains of arbitrary spin~\cite{scs,scslong,ss}. Here a conserved quantity is called nontrivial if its range is at least three. No intermediate model possesses a finite but nonzero number of independent nontrivial local conserved quantities. Remarkably, in both classes, one arrives at exactly the same classification by asking whether the Hamiltonian can be obtained from a regular solution of the Yang--Baxter equation (Sec.~\ref{sec:results}).

We call this sharp separation between integrable and nonintegrable systems in properties beyond solvability, with no room for intermediate behavior, the \textbf{quantum integrability dichotomy}.

Meanwhile, operator growth in quantum many-body systems has attracted considerable attention in connection with quantum chaos and thermalization~\cite{parker,cao,noh}. There are several ways to quantify operator growth. Here, following Refs.~\cite{parker,cao,sur,roldan}, we quantify the growth of a local operator $O(t)=e^{\ii tH}Oe^{-\ii tH}$ by
\[
 M_n(O)=\left\|\left.\frac{d^n O(t)}{dt^n}\right|_{t=0}\right\|_2^{1/n}
       =\left(\int |\omega|^{2n}\,d\mu_O(\omega)\right)^{1/(2n)},
\]
where $\|\cdot\|_2$ is the normalized Hilbert--Schmidt norm at infinite temperature and $\mu_O$ is the spectral measure of the autocorrelation function of $O$. The thermodynamic limit is taken at each fixed order $n$.

Parker et al.\ proposed the universal operator growth hypothesis, according to which local operators orthogonal to the conserved quantities in generic nonintegrable systems grow as fast as locality permits~\cite{parker}. In one dimension, this corresponds to $M_n(O)=\Theta(n/\log n)$~\cite{parker,bouch,ad}. Numerical studies support this hypothesis~\cite{parker,noh,hev,de}, and Cao proved maximal growth of the frequency moments for a local spin in the mixed-field Ising chain~\cite{cao}. Slower growth is known in integrable systems. For instance, the longitudinal spin component in the critical transverse-field Ising chain exhibits $M_n(O)=\Theta(\sqrt n)$, as follows from its exact autocorrelation function~\cite{noh,bj,cp}.

Shiraishi and Tasaki~\cite{stgrowth} also discussed the quantitative relation between the absence of nontrivial local conserved quantities and operator growth.

In this paper, we prove that the distinction in operator growth observed in individual integrable and nonintegrable models holds without exception throughout the two classes of spin chains introduced above.

First, we prove that in any regular Yang--Baxter integrable system, every local operator satisfies
\[
 M_n(O)=O(\sqrt n).
\]
This result holds for arbitrary finite local Hilbert space dimension and does not require the $R$-matrix to be of difference form.

Second, we prove that every nonintegrable system in the two classes of spin chains introduced above exhibits maximal operator growth. Specifically, for any single-site observable $O$ that is not proportional to the identity, we have
\[
 M_n(O)=
 \begin{cases}
 O(\sqrt n)&\text{integrable},\\
 \Theta(n/\log n)&\text{nonintegrable}.
 \end{cases}
\]

Thus, within these classes, \textbf{a system is nonintegrable if and only if it exhibits maximal operator growth.} In particular, for any fixed nonscalar single-site observable, no model exhibits growth faster than $\sqrt n$ but slower than $n/\log n$. The Yang--Baxter equation, the existence of local conserved quantities, and operator growth thus yield exactly the same classification. This result lends further support to the quantum integrability dichotomy.

There is no need to choose the observable according to the Hamiltonian. For instance, the time evolution of the $z$ component of the spin at the origin alone reveals whether the chain possesses infinitely many local conserved quantities of arbitrarily large range or none of range three or greater.

We note that for any fixed nonconserved single-site observable, the same separation holds for ratios of nested-commutator norms at consecutive orders. We also prove that the real-time Krylov complexity of any fixed local operator grows at most quadratically in every regular Yang--Baxter integrable chain. We neither assume nor determine asymptotic formulas for individual Lanczos coefficients.

Our results also reveal an intriguing connection between local conserved quantities and autocorrelation functions. On a finite ring, projection onto a conserved quantity contributes to the time average of an autocorrelation function, i.e., its weight at zero frequency~\cite{mazur,suzuki,zotos}. This contribution can vanish in the thermodynamic limit. For example, when the total magnetization $Q_L=\sum_j Z_j$ is conserved, the projection of $Z_0$ onto $Q_L$ has weight $|\tau(Q_L Z_0)|^2/\tau(Q_L^2)=1/L$. Moreover, a single time derivative removes all zero-frequency weight. Nevertheless, the presence or absence of local conserved quantities is also reflected in the high-frequency tail of the spectrum. Numerical studies have explored this possibility using time series of the total magnetization and matrix elements of observables~\cite{ehf,leblond}. We prove that the total spectral weight at frequencies $|\omega|\geq\Omega$ decays as $e^{-\Theta(\Omega^2)}$ for square-root growth and as $e^{-\Theta(\Omega\log\Omega)}$ for maximal growth.

Operator growth further distinguishes different types of integrable systems. In isotropic spin chains of arbitrary spin with nontrivial interactions, every integrable system exhibits $\Theta(\sqrt n)$ growth. In reflection-symmetric spin-$1/2$ chains, minimizing the growth rate over all spin directions yields
\[
 \min_{|\bm u|=1} M_n(\bm u\cdot\paul_0)=
 \begin{cases}
 0 & \text{commuting},\\
 \Theta(1)&\text{noncommuting free},\\
 \Theta(\sqrt n)&\text{interacting integrable},\\
 \Theta(n/\log n)&\text{nonintegrable}.
 \end{cases}
\]
In this class, we thus obtain what might be called a \emph{tetrachotomy} of operator growth.

Another motivation for this work is to ask whether the quantum integrability dichotomy manifests itself in computational complexity. When we say that integrable systems are “solvable,” how much less computational effort is required to obtain a given physical quantity in an integrable system than in a nonintegrable one? We consider the problem of simulating the output distribution of a single-spin measurement when the evolution time is specified by an unknown phase gate. We establish a direct relation between its quantum query complexity and operator growth. As a consequence, we obtain a rigorous separation in quantum query complexity between integrable and nonintegrable systems in both classes of spin chains.

The remainder of this paper is organized as follows. In Sec.~\ref{sec:results}, we state our main results. In Sec.~\ref{sec:prior}, we discuss their relation to previous studies. Section~\ref{sec:mechanisms} outlines the main ideas of the proofs. In Sec.~\ref{sec:transfer}, we establish the general upper bound for Yang--Baxter integrable systems. In Secs.~\ref{sec:iso} and~\ref{sec:qubits}, we characterize integrability via operator growth in isotropic chains of arbitrary spin and reflection-symmetric spin-$1/2$ chains, respectively. In Sec.~\ref{sec:queries}, we discuss the implications for high-frequency spectral tails, Krylov complexity, and quantum query complexity. We conclude in Sec.~\ref{sec:discussion} with a discussion of future directions.
\clearpage

%% file: results.tex
\section{Setting and main results}\label{sec:results}
\subsection{Growth of time derivatives}
Consider a uniform nearest-neighbor chain $H_L=\sum_{j=1}^L h_{j,j+1}=H_L^\dagger$ with periodic boundary conditions and local dimension $d<\infty$. On a ring, let $\Tr$ denote the ordinary trace, $\tau=d^{-L}\Tr$ the normalized trace, and $\tr$ the normalized single-site trace. We write $\|A\|_2^2=\tau(A^\dagger A)$. By a single-site observable we mean a nonscalar Hermitian operator $O$ at the origin. Unless stated otherwise, we take $\tau(O)=0$ and $\|O\|_2=1$. Define
\[
 M_n(O)=\|\ad_H^n O\|_2^{1/n}
       =\left(\int|\omega|^{2n}\,d\mu_O(\omega)\right)^{1/(2n)},
 \qquad \ad_H A=[H,A].
\]
Here $\mu_O$ is the spectral measure of $\ad_H$ in $O$. On a finite ring, the pair $i,j$ contributes weight $d^{-L}|O_{ij}|^2$ at the energy difference $E_i-E_j$. If the initial support has width $D$, the support after $n$ commutators has width at most $D+2n$. Thus at each order the moment stabilizes on sufficiently long chains. Growth throughout this paper refers to these derivatives. We fix the couplings, local dimension, and observable unless indicated otherwise. Constants may depend on them.

Writing $O(t)=e^{\ii tH}Oe^{-\ii tH}$ gives $\|O^{(n)}(0)\|_2=M_n^n$. The derivative of order $2n$ of $\tau(O(t)O)$ at zero is $(-1)^n M_n^{2n}$. Hermiticity makes $\mu_O$ symmetric. We establish existence and uniqueness of the infinite-chain measure in Sec.~\ref{sec:queries}. The order of limits matters since the energy bandwidth bounds $M_n$ at fixed length.

Both $\Theta$ and $\asymp$ indicate upper and lower bounds up to positive constant factors, and $\lesssim$ denotes an upper bound up to a constant. We require no uniformity as the couplings approach an integrable point.

\subsection{Regular Yang--Baxter solutions and operator growth}
Let $P$ exchange two sites. On an ordinary tensor product, suppose that a matrix $R$ holomorphic in two variables in a complex neighborhood of the origin satisfies
\[
 R_{12}(u,v)R_{13}(u,w)R_{23}(v,w)
 =R_{23}(v,w)R_{13}(u,w)R_{12}(u,v),\qquad R(0,0)=P
\]
Put $\ck R=PR$. Define the transfer matrix and its shift-normalized version by
\[
 t_L(z)=\Tr_a\!\left[R_{a1}(z,0)\cdots R_{aL}(z,0)\right],
 \qquad \ck t_L(z)=t_L(0)^{-1}t_L(z)
\]
We call the chain regular Yang--Baxter integrable if $H_L=\ck t_L'(0)$ for all sufficiently long rings with the same $R$. We may choose the energy origin freely since multiplying $R(u,v)$ by $e^{c(u-v)}$ adds $cLI$ to $H_L$.

\result{Proposition 1. General upper bound}
In a regular Yang--Baxter integrable chain, for every fixed local operator $O$ and on sufficiently long rings at each order,
\[
 \|\ad_{H_L}^{n}O\|_{\rm op}\le C_O B^n\sqrt{n!},\qquad
 M_n(O)=O(\sqrt n).
\]
The constants are independent of $n,L$. The matrix $R(u,v)$ need not depend only on $u-v$. See Sec.~\ref{sec:transfer} and Appendix~\ref{app:ybe} for the proof.

\subsection{Classification in two families of chains}
\result{Theorem A. Isotropic chains of arbitrary spin}
Let each site carry the irreducible spin-$S$ representation with $S>0$, and let the SU(2)-invariant density $h$ be Hermitian and nonscalar. Consider the following three-site condition
\[
     [h_{12}+h_{23},[h_{12},h_{23}]]=Y_{23}-Y_{12}
     \quad\text{for some two-site operator $Y$.}\tag{R}\label{eq:R}
\]
For every single-site observable $O$,
\[
 M_n(O)=\begin{cases}
       \Theta(\sqrt n) & \eqref{eq:R}\text{ holds},\\
       \Theta(n/\log n) & \eqref{eq:R}\text{ fails}.
       \end{cases}
\]
Condition \eqref{eq:R} is known as the Reshetikhin condition. The two rates correspond respectively to the existence of local conserved quantities of every range $k\ge3$ and their absence for all such $k$~\cite{ss}. We prove the theorem in Sec.~\ref{sec:iso}.

\result{Theorem B. Reflection-symmetric spin-$1/2$ chains}
Consider a uniform chain whose two-site density is symmetric under exchange. Diagonalizing its real symmetric coupling matrix by a common spin rotation and dropping a scalar gives
\[
 H=\sum_j(aX_jX_{j+1}+bY_jY_{j+1}+cZ_jZ_{j+1}+\bm h\cdot\paul_j).
 \tag{1}\label{eq:qubit}
\]
We write $XX$, etc., for products on neighboring sites. Allowing a common choice of axes at all sites, classify the chains in the following order.
\begin{enumerate}[label=(\roman*)]
\item Commuting chains of the form $cZZ+hZ$, including chains without interactions.
\item Noncommuting free chains of the form $aXX+bYY+hZ$ outside (i).
\item Interacting integrable chains, comprising zero-field XYZ chains with $abc\ne0$ and chains of the form $J(XX+YY)+\Delta ZZ+hZ$ with $J\Delta\ne0$.
\item Nonintegrable chains, comprising all remaining cases.
\end{enumerate}
The minimum growth rate over single-site observables satisfies
\[
 \rho_n:=\min_{|\bm u|=1}M_n(\bm u\cdot\paul_0)
 =\begin{cases}
   0 & \text{(i) commuting},\\
   \Theta(1)&\text{(ii) noncommuting free},\\
   \Theta(\sqrt n)&\text{(iii) interacting integrable},\\
   \Theta(n/\log n)&\text{(iv) nonintegrable}.
 \end{cases} \tag{G}\label{eq:G}
\]
The minimum is taken independently at each order. In (iii) and (iv) the same two-sided estimates hold for every axis with constants independent of the axis. In (i) growth is bounded in all directions. In (ii) the $Z$ direction in the displayed parametrization gives $\Theta(1)$, whereas any fixed direction with a transverse component gives $\Theta(\sqrt n)$. See Sec.~\ref{sec:qubits} for the proof.

\result{Corollary. The quantum integrability dichotomy}
Within each family of Theorems A and B the following are equivalent.
\begin{enumerate}[label=(\arabic*)]
\item The chain is regular Yang--Baxter integrable.
\item It has independent local conserved quantities of arbitrarily large range (as defined in Sec.~\ref{sec:prior}).
\item Every fixed local operator $O$ satisfies $M_n(O)=O(\sqrt n)$.
\item Some single-site observable $O$ satisfies $M_n(O)=o(n/\log n)$.
\end{enumerate}
If these conditions fail, every single-site observable exhibits maximal growth. Thus one may fix the measurement direction in advance.

\begin{proof}
Proposition 1 gives (1) $\Rightarrow$ (3), which implies (4). Condition (4) excludes failure of \eqref{eq:R} in Theorem A and case (iv) in Theorem B. By the classification via conserved quantities~\cite{ss,scs,scslong}, the remaining chains are exactly those satisfying (2). They all satisfy (1) by sufficiency of \eqref{eq:R} for isotropic chains~\cite{ssi} and by the construction at the end of Sec.~\ref{sec:qubits} for spin $1/2$.
\end{proof}

\subsection{Local spectra and computational complexity}
\result{Corollary C. Cumulative spectral tails and phase queries}
For a fixed single-site observable in Theorems A and B let $W_O(\Omega)=\mu_O\{|\omega|\ge\Omega\}$ on the infinite chain. Consider the following related task on a ring. Write $B=O/\|O\|_{\rm op}$. Sample one bit with probability
\[
 p(\theta)=\tfrac12\big[1+\tau(B e^{\ii s\theta H_L} B e^{-\ii s\theta H_L})\big]
\]
of returning 1. This describes a local bias at the origin followed after time $s\theta$ by a binary measurement at the origin with effect $(I+B)/2$ (Sec.~\ref{sec:queries}).

The Hamiltonian $H_L$ and $O$ are known. The only access to the unknown $\theta\in[-1,1]$ is through the gate $\operatorname{diag}(1,e^{\ii\theta})$ and its inverse. Adaptive operations are allowed and postselection is excluded. For positive integers $s$ and $L\ge4s$, let $D_s$ be the minimum worst-case number of queries for sampling within total variation distance $2^{-s}$ for every $\theta$ in the interval. For $[H,O]\ne0$ we have, uniformly in $L\ge4s$,
\[
\begin{array}{c|c|c}
 M_n(O) & W_O(\Omega)\quad(\Omega\text{ sufficiently large}) & D_s\\ \hline
 \Theta(1) & 0 &\Theta(s)\\
 \Theta(\sqrt n) & \exp[-\Theta(\Omega^2)] &\Theta(s^{3/2})\\
 \Theta(n/\log n) & \exp[-\Theta(\Omega\log\Omega)] &\Theta(s^2/\log s)
\end{array}
\]
In particular, $D_s=\Theta(s M_s(O))$. If $[H,O]=0$, then $\mu_O$ is a point mass at zero and $D_s=0$. The last column counts all queries and excludes the cost of implementing known gates.

In cases (i)--(iv) of Theorem B the minimum query counts over measurement axes chosen separately at each $s$ are, respectively,
\[
 0,\qquad \Theta(s),\qquad \Theta(s^{3/2}),\qquad \Theta(s^2/\log s)
\]
for a uniform accuracy guarantee over the entire promised interval at each chosen axis.

%% file: background.tex
\noskipsection{Relation to previous work}\label{sec:prior}
\subsection{Local conserved quantities and Yang--Baxter integrability}
The range of a conserved quantity $Q_L$ commuting with $H_L$ is the smallest $k$ for which it is a sum of terms supported on intervals of $k$ consecutive sites. For example, $\sum_j X_j X_{j+4}$ is a two-body operator of range five. We fix the range and consider sufficiently long rings. We call conserved quantities of range at least three nontrivial. Conserved quantities of distinct ranges are linearly independent.

For reflection-symmetric nearest-neighbor spin-$1/2$ chains, studies of the XYZ chain in a field~\cite{shxyz} and the mixed-field Ising chain~\cite{chiba} preceded a classification covering all couplings~\cite{scs,scslong}. The integrable entries of Table I in Ref.~\cite{scs} are (i)--(iii) in Theorem B, and the nonintegrable entries form (iv). Shiraishi and Sanatani~\cite{ss} proved the same dichotomy for isotropic chains of arbitrary spin (see Refs.~\cite{pl,hyc} for earlier work on $S=1$).

Logarithmic derivatives of the transfer matrix in integrable chains give local conserved quantities~\cite{faddeev,structure,gm}. Conversely, starting with a Hamiltonian density, the first nontrivial condition in the expansion of the difference-form Yang--Baxter equation is \eqref{eq:R}. Sanatani, Shiraishi, and Ishii~\cite{ssi} proved sufficiency in finite local dimension when the Hamiltonian is diagonalizable on all sufficiently long rings. Their Theorem 1 and Lemma S.10 give the solution holomorphic near the origin needed here. Hermiticity ensures diagonalizability. In Sec.~\ref{sec:iso} we relate the criterion in Ref.~\cite{ss} to \eqref{eq:R}. In Sec.~\ref{sec:qubits} we construct a two-variable solution for the XXZ chain in a longitudinal field.

\subsection{Time derivatives, Lanczos coefficients, and high frequencies}
Operator growth has several meanings. The spatial reach of an operator at real times is related to quasiparticle motion even in integrable systems~\cite{front}. We study derivatives at time zero. For instance, $Z_0(t)$ in a free XY chain can spread over long distances while its frequency spectrum remains bounded.

\midtitle{Short-time expansions at infinite temperature}
Frequency moments have been computed to determine short-time dynamics in Heisenberg~\cite{sur,nagao} and XYZ~\cite{roldan,stolze} chains. For the isotropic Heisenberg chain, Böhm and Leschke~\cite{boehm,boehm2} obtained expansions through $t^{30}$ at spin $1/2$ and $t^{18}$ at spin 1. Expressing the derivative of order $2n$ as an inner product of two $n$-fold commutators~\cite{roldan,stolze} gives $(-1)^n M_n^{2n}$ for coincident sites. We ask how fast these moments grow with their order.

Some free systems admit all-order results. Sur, Jasnow, and Lowe~\cite{sur2} conjectured a Gaussian autocorrelation for a transverse spin in the zero-field XX chain from its moments. The corresponding spin components in the XX and critical transverse-field Ising chains admit exact solutions~\cite{bj,cp}. Florencio and Lee~\cite{fl} compared them using recurrence relations. A normalized autocorrelation $e^{-at^2}$ gives $M_n^{2n}=a^n(2n)!/n!$, hence square-root growth for $a>0$.

\midtitle{Diagnostics based on Lanczos coefficients}
The recursion method for autocorrelations~\cite{vis} tridiagonalizes $\ad_H$ in operator space starting from normalized $O$. The hypothesis of Parker et al.~\cite{parker} concerns the growth of its off-diagonal Lanczos coefficients $b_j$. For a symmetric measure the diagonal vanishes and $M_n^{2n}$ sums the weights of nonnegative up-down paths of length $2n$ from height zero back to zero. Edge $(j-1,j)$ has weight $b_j$. Keeping the path that first ascends $n$ times for a lower bound and counting at most $4^n$ paths for an upper bound gives
\[
  (b_1\cdots b_n)^{1/n}\le M_n\le 2\max_{1\le j\le n} b_j .
\]
Thus $b_j\asymp\sqrt j$ implies $M_n\asymp\sqrt n$, and the conjectured $b_j\asymp j/\log j$ in generic nonintegrable chains implies $M_n\asymp n/\log n$. Conversely, these bounds alone give no control over oscillations in individual $b_j$. Equation (22) of Ref.~\cite{parker} also assumes orthogonality of $O$ to all conserved quantities. Zero-frequency weight drops out of every positive moment, so our criterion requires no such assumption.

For interacting integrable systems, Parker et al.~\cite{parker} and Loizeau, Peacock, and Sels~\cite{loiz} reported Lanczos coefficients consistent with square-root growth for the spin current of the XXX chain. Ermakov~\cite{erm} reported similar behavior for the total magnetization of a one-dimensional Potts chain.

Weisse, Gerstner, and Sirker~\cite{wgs}, discussing the single-site operator $Z_0$ as a density of the conserved total magnetization, expressed the expectation that integrability would make no difference to local operator growth. Their symbolic calculations of nested commutators include the clean XXX chain and probe the ratio of normalized Hilbert--Schmidt norms at consecutive orders (Fig.~14). The observation of superexponential growth of the norms themselves is consistent with both square-root and maximal growth of $M_n$. In Sec.~\ref{sec:queries} we distinguish these regimes directly using the ratio for uniform chains. For instance, for $Z_0$ in the XXX chain the ratio is $\Theta(\sqrt n)$.

For a transverse-field Ising chain perturbed by a weak uniform longitudinal field $g>0$, Noh~\cite{noh} found numerical evidence for a crossover order proportional to $|\log g|$ in $b_j$ for a local transverse spin. Bhattacharjee, Andreanov, and Flach~\cite{bhat} estimated time scales from finite-chain Lanczos coefficients in the two limits obtained by sending either field to zero. Heveling, Wang, and Gemmer~\cite{hev} found support for the hypothesis in the Ising chain, but the expected asymptotic regime was not apparent at accessible orders in the XXZ chain with next-nearest-neighbor interactions. The latter interactions fall outside Theorem B. Our results concern fixed couplings and leave the crossover order near integrable points open.

\midtitle{The one-dimensional upper bound and lower bounds for nonintegrable chains}
Araki~\cite{araki} proved entire analyticity in complex time for local operators with one-dimensional finite-range interactions. The operator norm estimate of Bouch~\cite{bouch} implies $M_n=O(n/\log n)$ (see also Refs.~\cite{parker,cao,ad} and Lemma 2). Cao~\cite{cao} proved saturation for the mixed-field Ising chain
\[
 H=\sum_j(JZ_jZ_{j+1}+h_X X_j+h_Z Z_j),\qquad Jh_X h_Z\ne0
\]
by aligning the signs of transitions between Pauli strings and counting paths. In our notation the lower bound of Eq.~(25) of Ref.~\cite{cao} reads, for sufficiently large $n$,
\[
 \int |\omega|^{2n}\,d\mu_{Z_0}(\omega)
 \ \ge\ \left(\frac{c\,n}{\log n}\right)^{2n},
 \qquad\text{hence}\qquad M_n(Z_0)\gtrsim \frac n{\log n}
\]
Here $c>0$ depends on the couplings. Cao also applied the argument to disordered chains with a positive lower bound on both fields and the interaction. In this setting Sirker~\cite{sirker} obtained a lower bound of the same order using only the component of the $n$-fold commutator with a specified support length $\ell_n\asymp n/\log n$.

For the uniform mixed-field Ising chain, Uskov and Lychkovskiy~\cite{usk} computed high moments of the total magnetization symbolically. For $X_0$ and $Z_0$, Monte Carlo sampling of paths by De et al.~\cite{de} revealed a logarithmic correction consistent with $n/\log n$ in the square root of the ratio of successive even moments.

Shiraishi and Tasaki~\cite{stgrowth} proved a lower bound on the product of Lanczos coefficients for spin systems in two or more dimensions. They also considered the one-dimensional model
\[
 H=-\sum_j(J_X X_jX_{j+1}+J_Y Y_jY_{j+1}+hY_j),\qquad J_XJ_Yh\ne0.
\]
For the initial operator $X_0$, their Theorem A.5 gives
\[
 \prod_{j=1}^n b_j\ge\gamma^n\lfloor n/2\rfloor!,\qquad \gamma>0.
\]
The relation between $b_j$ and $M_n$ given above then yields $M_n(X_0)=\Omega(\sqrt n)$. They asked whether one could prove that the Lanczos coefficients of this model grow at the rate expected in one-dimensional nonintegrable systems.

By Theorem B(iv), both chains, along with every other nonintegrable reflection-symmetric nearest-neighbor spin-$1/2$ chain, satisfy $M_n(O)=\Theta(n/\log n)$ for every nonscalar single-site observable $O$. The lower bound holds even when the measurement axis varies with the order. The asymptotic behavior of the individual Lanczos coefficients remains open.

\midtitle{High-frequency tails and integrability}
Elsayed, Hess, and Fine~\cite{ehf} asked whether the high-frequency tail could diagnose integrability in quantum systems. They reported an apparently exponential tail in a time series of the total magnetization even for an integrable 16-site XXZ chain. For translation-averaged two-body operators in the XXZ chain, LeBlond et al.~\cite{leblond} averaged squared matrix elements between energy eigenstates by frequency and observed Gaussian decay beyond an exponential regime. LeBlond and Rigol~\cite{lr} reported a similar trend for local two-body operators. These numerical observations depend on the observable and the frequency window accessible at finite size. We take the thermodynamic limit first at each order for single-site observables and compare cumulative high-frequency weights. Section~\ref{sec:queries} gives two-sided estimates without assuming a density.

\midtitle{Connections between the proofs}
Cao~\cite{cao} asked for an analytic identification of interacting models with atypical growth of Krylov complexity, highlighting Bethe-integrable systems as candidates. We give a quadratic upper bound in time for regular Yang--Baxter integrable chains in Sec.~\ref{sec:queries}. Appendix A of Cao's paper uses motion of Majorana modes filling a half-line and the harmonic oscillator commutation relation in a free Ising chain. The free-chain argument of Sec.~\ref{sec:qubits} is closely related. Appendix~\ref{app:ybe} uses the same commutation relation in an auxiliary space to extract derivatives from transfer matrices of interacting chains.

For general couplings we cannot assume a basis making every path nonnegative. On the nonintegrable side we must isolate a component in which many contributions survive cancellation. On the integrable side we need an identity controlling a large sum of terms at once. We address these two problems separately.

%% file: mechanisms.tex
\noskipsection{Proof strategy and two lower bounds}\label{sec:mechanisms}
\subsection{What to count}
In the expansion of $[H,[H,\dots,[H,O]\dots]]$, a history specifies which bond acts at each step. If the first $p$ steps all extend the support to the right, the bonds are uniquely determined. Thereafter a step may act anywhere along an interval of length $p$. Our three estimates use this freedom in different ways.

\keypoint{Lower bound for maximal growth.} Specify $m$ separated components absent after pure extension. If each takes one step to create, $m$ extra steps suffice, with $m!$ choices of order. The choice of components matters because spare steps allow other histories to cancel the contribution. Section~\ref{sec:iso} shows how the impossibility of finding even one such component forces \eqref{eq:R}.

\keypoint{Lower bound for square-root growth.} Moving $m$ particles by $m$ steps each requires $m^2$ steps with effectively order $m$ choices per step. A shortest-distance argument excludes other histories. The two sides of a commutator carry opposite signs, so a count of particle moves alone leaves a cancellation problem. Lemma 3 evaluates the signed sum.

\keypoint{Upper bound for square-root growth.} We again use the fact that moving $k$ particles across a cut takes at least $k^2$ steps. Here the particles record derivative orders. The Yang--Baxter equation allows us to exchange $k$ forward and $k$ inverse rows at a cost of $k^2$ crossings. Section~\ref{sec:transfer} explains the resulting proof of Proposition 1.

\subsection{From one factorial to all orders}
\result{Lemma 2. General upper bound and factorial amplification}
Write $\{A,B\}=-\ii[A,B]$ and $\kk O=\{H,O\}$. Powers of $\kk$ and $\ad_H$ have identical norms. Use the normalized Hilbert--Schmidt norm $\|\cdot\|_2$ and center and normalize $O$ so that $\|O\|_2=1$. Since $\ad_H$ is self-adjoint in this inner product, its spectral measure $\mu$ in $O$ is a probability measure. Hence $M_n=(\int|\omega|^{2n}d\mu)^{1/(2n)}$ is nondecreasing in $n$.

\midtitle{General upper bound}
Track the interval containing all sites visited so far. Either of its two boundary bonds can extend it. With $k$ extensions in total there are at most $k+1$ internal choices at any step starting from one site. An unsubscripted norm denotes the operator norm. Each commutator costs at most $2\|h\|$, and the times and directions of extensions admit at most $3^n$ choices. Thus
\[
 \|\kk^n O\|\le \|O\|(6\|h\|)^n \max_{0\le k\le n}(k+1)^{n-k}
                      \le \|O\|\big(C n/\log(n+2)\big)^n.
\]
For the last inequality split off $k\le\sqrt n$ and use $(k+1)^{1-k/n}\le(k+1)e^{-k\log n/(2n)}$ in the remaining range. For fixed initial width $D$, replacing $k+1$ by $k+D$ gives the same order.

\midtitle{Amplification}
Place the same single-site observable at the origin and at a distance $R$. Suppose that for each sufficiently large integer $m$ we can choose $R,p=O(m)$ such that, for positive constants $c,C$ independent of $m$,
\[
 U=\{O_R,\kk^p O_0\},\qquad
 \|U\|_2\le C^m,\qquad \|\kk^m U\|_2\ge c^m m! . \tag{N1}\label{eq:N1}
\]
Then $M_n(O)\gtrsim n/\log n$. Indeed, applying monotonicity to $U/\|U\|_2$ gives, for $q\ge m$,
\[
 \|\kk^q U\|_2\ge\|\kk^m U\|_2^{q/m}\|U\|_2^{1-q/m}\ge (c'm)^q .
\]
where we used $m!\ge(m/e)^m$ and $m\le q$. On the other hand the Leibniz rule with $n=p+q$ gives
\[
 \|\kk^q U\|_2\le 2\sum_{j=0}^q\binom qj
                 \|\kk^j O_R\|\,\|\kk^{n-j}O_0\|_2\le C_d^n M_n(O)^n .
\]
Here the conversion to operator norm costs at most $d^{j+1/2}$ since the support has width at most $2j+1$, and both moment roots are bounded by $M_n$. Choose $m=\lfloor n/\log n\rfloor$. Then $q=n-p\ge m$ for large $n$ and $(p/n)\log m=O(1)$. Hence $M_n(O)\gtrsim m^{q/n}\gtrsim n/\log n$. If the bounds on $p,R$ and the constants in \eqref{eq:N1} are uniform in the axis, this conclusion holds even for a fresh choice of axis at each order.

\bars{The distant copy $O_R$ selects the part that has reached site $R$. It disappears in the binomial estimate, leaving a statement about the original observable alone.}
\note{All computations may be performed on a ring large enough to avoid wraparound. Each finite-order moment with the normalized trace then stabilizes.}

\subsection{Square tableaux and commutator signs}
\result{Lemma 3. A matrix element for motion across a square}
Let $m$ particles fill the left $m$ sites. A particle may move one step right when its neighbor is vacant. Moving all the particles to the right $m$ sites takes $m^2$ steps. Write $f_m$ for the number of shortest histories.

Represent step $j$ of the $i$th particle from the right by cell $(i,j)$. This step is allowed once the cells above and to the left have been filled, so $f_m$ counts standard Young tableaux of square shape. Ordering cells by $i+j$ while permuting those on each diagonal of length $\ell_d$ gives
\[
 f_m\ge\prod_d\ell_d!\ \ge\ \frac{(m^2)!}{(2m-1)^{m^2}}
                   \ \ge\ \bigg(\frac{m}{2e}\bigg)^{m^2}.
\]
The middle inequality bounds a multinomial coefficient by the total number of words of length $m^2$ over $2m-1$ symbols.

\begin{center}
\begin{tikzpicture}[scale=.57]
\foreach \i in {0,1,2,3}{
\fill[teal] (\i,0) circle (.27);
\draw[teal,thick] (4+\i,0) circle (.27);
\draw[stone,thick] (\i,-2) circle (.27);
\fill[redink] (4+\i,-2) circle (.27);}
\draw[->,thick,navy] (2,-1)--(5,-1) node[midway,above,font=\small] {$16$};
\foreach \i in {0,...,3}{\foreach \j in {0,...,3}{
\pgfmathtruncatemacro{\dnum}{\i+\j+1}
\filldraw[draw=white,fill=teal!15] (10+\i,.95-\j) rectangle (11+\i,-.05-\j);
\node[navy,font=\small] at (10.5+\i,.45-\j) {\dnum};}}
\end{tikzpicture}
\end{center}
\note{Motion for $m=4$. The numbers on the right are $i+j-1$. Even if smaller numbers go first, cells with equal numbers may appear in any order. We now extract this count from commutators of a particle insertion.}

On sites $1-m,\ldots,m$, put $\LL=\{1-m,\ldots,0\}$, $\RR=\{1,\ldots,m\}$ and $\LL'=\LL\setminus\{0\}$. Let $T$ sum all allowed right hops with unit amplitude. Let $S^+_0$ insert a particle if site zero is vacant and give zero otherwise. Including all commutator signs, we have
\[
         \mt{\RR}{\ad_T^{m^2}(S^+_0)}{\LL'}=2^{m-1} f_m. \tag{S}\label{eq:square}
\]
Represent particles by an exterior product in increasing order of position. Let $\Gamma(U)$ apply $U$ to every factor. For the one-particle right shift $r$ and $U=e^{tr}$ we have $e^{tT}=\Gamma(U)$, since the generator moves one factor at a time and occupied targets give zero. Let $P_-$ project onto negative sites. Left exterior multiplication $c^\dagger_0$ requires a reordering sign, so $S^+_0=c^\dagger_0\Gamma(I-2P_-)$. Thus $e^{tT}S^+_0e^{-tT}\ket{\LL'}$ is the exterior product of $U\ket0$ followed by the vectors
\[
 U(I-2P_-)U^{-1}\ket y=\ket y-2UP_-U^{-1}\ket y
\]
for $y\in\LL'$. The first term vanishes upon projection onto the target. Since $P_-U^{-1}$ is unit triangular on $\LL'$, moving $U\ket0$ to the end leaves $2^{m-1}\mt{\RR}{e^{tT}}{\LL}$. Substitute $\mt{\RR}{e^{tT}}{\LL}=t^{m^2} f_m/(m^2)!$ and compare coefficients of $t^{m^2}$ to obtain \eqref{eq:square}.

Suppose the two test vectors have norm product at most $e^{O(m^2)}$ and their matrix element has modulus at least $e^{-C m^2}f_m$ at order $p=m^2+O(m)$ on an interval of length $O(m^2)$. Normalizing the trace costs at most a factor $e^{C'm^2}$ in the norm, so $M_p\gtrsim m$. For any large $n$ take $m=\lfloor\sqrt n/2\rfloor$. Then $p\le n$ and $m\asymp\sqrt n$, so monotonicity gives $M_n\gtrsim\sqrt n$.

%% file: transfer.tex
\noskipsection{The Yang--Baxter upper bound}\label{sec:transfer}
We outline the proof of Proposition 1. Use $a$ for the auxiliary space and order the product by increasing site number,
\[
  t_L(z)=\Tr_a R_{a1}(z,0)\cdots R_{aL}(z,0),\quad
  \ck t_L(z)=t_L(0)^{-1}t_L(z),\qquad \ck R=P R .
\]
Here $t_L(0)$ shifts by one site. Write $q=\partial_1\ck R(0,0)$, so that $R_{aj}(z,0)=P_{aj}(I+zq_{aj}+O(z^2))$. Differentiating one factor and moving through the next swap gives $q_{aj}P_{a,j+1}=P_{a,j+1}q_{j+1,j}$. Thus $\ck t_L'(0)=\sum_j q_{j+1,j}$ in this convention. The boundary term has the same form by cyclically permuting the auxiliary trace, since matrix elements on distinct sites commute. Write $\Ad_B(A)=BAB^{-1}$.

\subsection{Why a direct derivative estimate falls short}
The commuting maps $G(z)=\Ad_{\ck t_L(z)}$ satisfy $G(0)=I$ and $G'(0)=\ad_H$. The derivative $G^{(n)}(0)$ need not equal $G'(0)^n$. Already at second order a coefficient of $\log G$ enters. One could take the linear term in each of $n$ independent variables in $G(z_1)\cdots G(z_n)$, but this uses too many rows.

Appendix~\ref{app:ybe} uses minors of a lower triangular matrix built from the coefficients of $G$. Start with $n$ consecutive occupied positions $\Omega$ and move one particle at a time to a vacant right neighbor. If $f_Y$ counts histories reaching $Y$ after $n$ steps and $A_Y$ is the corresponding minor, then
\[
       G'(0)^n=\sum_Y f_Y A_Y,\qquad \sum_Y f_Y^2=n!.
\]
Reducing the first $n$ rows of the coefficient matrix to the identity leaves a minor of size $k$, the number of particles outside the initial interval. Hence $k^2\le n$. The minor $A_Y$ can be extracted from a product of $k$ forward and $k$ inverse rows.

\subsection{Why the bound is independent of length}
Outside the support of $O$, each input and output is the identity. Cutting forward and inverse rows together makes the addition of one column a linear map on the cut. At the origin each crossing is a swap, so after $k$ columns all but one component of the initial information disappears. Near the origin the $k^2$ Yang--Baxter crossings between the two sets of rows specify this component exactly. The argument only uses finite orders.

The resulting estimate is $|\langle O,A_Y O\rangle_\tau|\le C_O B^n$. Since there are at most exponentially many configurations, the sum of squares gives $|\langle O,\ad_H^n O\rangle_\tau|\le C_O B_1^n\sqrt{n!}$. Even orders give Proposition 1. This requires both cancellation outside the support of $O$ and the bound $k^2\le n$ on the number of crossings. The proof requires neither a solution of Bethe equations nor completeness of a set of eigenstates.

%% file: isotropic.tex
\noskipsection{The dichotomy for isotropic chains}\label{sec:iso}
We prove Theorem A. Each total spin $j=0,\ldots,2S$ occurs once on two sites. The eigenvalues $\tfrac12(j(j+1)-2S(S+1))$ of $X=\bm S_1\cdot\bm S_2$ distinguish these spaces. An invariant operator acts as a scalar on each. Interpolation therefore gives a unique real polynomial $h=p(X)$ with $1\le r=\deg p\le2S$.

First relate the criterion of Ref.~\cite{ss} to ours. Set $D=[h_{12}+h_{23},[h_{12},h_{23}]]$. Up to sign, $D_3$ of Ref.~\cite{ss} is the component of $D$ traceless at both ends. This vanishes under \eqref{eq:R}. Conversely, if it vanishes, $D$ is a sum of terms on adjacent pairs. Rotation averaging each term preserves the sum and makes each term exchange symmetric by the decomposition above. Taking the reflection-odd part now expresses $D$ as a difference of two translates, giving \eqref{eq:R}.

\subsection{When the three-site condition fails}
Set the commutator order in $U$ of Lemma 2 equal to the distance $R$. Every step must extend the support to the right. Specifying the component read off at the site left behind gives a finite matrix updating the operator at the leading edge. Linear combinations of such readings on a finite interval can vanish identically for shortest propagation. We ask whether one further step can make such a component nonzero.

For instance, write the interaction as $\sum_\alpha C_\alpha\otimes D_\alpha$. Reading the old site against $a$ updates a leading operator $x$ by
\[
 x\longmapsto\sum_\alpha \tr(a\{C_\alpha,x\})D_\alpha
\]
If an interval gives a zero matrix product, the corresponding component is absent regardless of the two surrounding intervals.

\midtitle{A factorial in the spin-1 Heisenberg chain}
In the vector representation label the Cartesian directions by $0,1,2$ and take $h=X=P-K$ with $K=\sum_{a,b}\ket{aa}\bra{bb}$. In this example use ordinary commutators and the unnormalized $O=\operatorname{diag}(1,-1,0)$. For $R=4m+1$ we have
\[
 \mt{1(0010)^m1}{\ad_H^m[O_R,\ad_H^R O_0]}{2(1022)^m2}=(-1)^m m! .
\]
Parentheses indicate a four-letter word repeated $m$ times. Use an open chain on sites $[-m,R+m]$ or a ring with $L>2(R+m)$, with identical exterior basis states outside $[0,R]$ in the bra and ket.

To see this, put $E_{ab}=\ket a\bra b$ and $W_i=E_{i+1,i+2}-E_{i+2,i+1}$ with indices modulo three. Use a row vector for the coefficients at the leading edge. Let $(A_{ab})_{ij}$ be the coefficient of $W_j$ in $\bra a[h,W_i\otimes I]\ket b$, contracting the first site. Direct multiplication gives $A_{ab}=E_{ba}-E_{ab}$ and the two endpoint factors for the $12$ entries are $-e_0^{\mathsf T}$ and $-e_0$. The second position in each block has $A_{00}=0$ and hence requires one step. Only the two bonds touching that position can contribute.

Form the matrix-valued two-site operator $\mathcal A=\sum E_{ab}\otimes E_{cd}\otimes A_{ab}A_{cd}$ and put $B_{ab,cd}=\mt{ac}{[h\otimes I,\mathcal A]}{bd}$. Since $B_{01,00}=E_{10}$ and $B_{00,12}=E_{12}-E_{21}$, each block gives
\[
 (B_{01,00}A_{12}+A_{01}B_{00,12})A_{02}
 =-E_{02}A_{02}=-E_{00}.
\]
The active bonds in different blocks are disjoint and allow $m!$ orders. This proves the identity. Both the norm for shortest propagation and the conversion cost from a matrix element to normalized norm are at most exponential in $m$, as required in Lemma 2.

\midtitle{Shortest propagation and the Reshetikhin condition}
Appendix~\ref{app:reverse} proves that if \eqref{eq:R} fails, then for any fixed single-site observable $O$ one can achieve \eqref{eq:N1} with $p=R=O(m)$.

The key is whether one extra step can produce a component absent under shortest propagation. If so, repeat its defining functional in $m$ separated locations and act once at each. All orders have identical coefficients, leaving $m!$. Otherwise the one-step action reduces to a difference of neighboring contributions. The Jacobi identity and rotation symmetry then force precisely \eqref{eq:R}. Thus every violation of \eqref{eq:R} gives \eqref{eq:N1} and hence maximal growth by Lemma 2.

\subsection{When the three-site condition holds}
For the upper bound use sufficiency and local analyticity from Ref.~\cite{ssi}. The periodic Hamiltonian is Hermitian and hence diagonalizable, so Proposition 1 applies to a difference-form solution with $\ck R(0)=I$ and $\ck R'(0)=h$. We turn to the lower bound.

\result{Lemma 4. Magnetization transferred in one step}
Condition \eqref{eq:R} implies $r>S$.

\keypoint{Proof.} Put $A=(S^+)^r$ and $B=A^\dagger$. Since $X=S_1^z S_2^z+(S_1^+S_2^-+S_1^-S_2^+)/2$, each step transfers at most $r$ units. Only $c A\otimes B$ raises the first site by $r$, with $c=2^{-r}[x^r]p(x)\ne0$. The component of \eqref{eq:R} changing the two ends by $(2r,-r)$ is
\[
          c^3 A^2\otimes[B,[B,A]]\otimes B ,
\]
on the left and zero on the right. Indeed, reaching the right end allows the left bond to appear at most twice. Both appearances must raise the left end by $r$. The remaining term is fixed by the change $-r$ at the right end. If $2r\le2S$, then $A^2\ne0$. Acting on the lowest weight gives $[B,A]\ne0$, and
\[
      \Tr(A[B,[B,A]])=-\Tr([B,A]^2)<0 .
\]
This is a contradiction.\hfill\qedsymbol

\midtitle{A matrix element visiting only two states}
Write $\ket k=\ket{-S+k}$ in the $S^z$ basis. Interpret $\ket0$ as a vacancy and $\ket r$ as a particle. Take $F=\ket r\bra0$ and realize $\LL',\RR$ of Lemma 3 using these two states, with all exterior sites vacant. On a sufficiently long open chain use $D=\sum_j j(S_j^z+S I)$. Insertion of $F$ at the origin leaves $D$ unchanged, and the two configurations differ by $rm^2$ in $D$. Thus in the $m^2$-fold commutator only steps transferring $r$ units to the right survive, both before and after the insertion.

Since $2r>2S$, double occupancy is impossible and the maximal-transfer terms cannot leave these two states. The amplitude per hop is $t_r=\mt{0,r}{h}{r,0}=c|\langle r|A|0\rangle|^2\ne0$. By \eqref{eq:square} of Lemma 3,
\[
       \mt{\RR}{\ad_H^{m^2}(F_0)}{\LL'}
                  =t_r^{m^2}2^{m-1} f_m .\tag{M}\label{eq:maxhop}
\]
The support lies in $[-m^2,m^2]$. On an open chain containing this interval the commutators agree with those on a sufficiently long ring. This gives $M_n(F)\gtrsim\sqrt n$, with a fixed rescaling of $F$ if needed.

\midtitle{Passing to an arbitrary observable}
The complex span of the rotation orbit of a fixed centered observable $O$ contains some $V_j$, $j>0$, in $\operatorname{End}(V_S)=\bigoplus_{j=0}^{2S} V_j$. For $s\in V_1$ and $x,y\in V_j$, $\Tr(s[x,y])=\Tr([s,x]y)$. Rotation generators act nontrivially on $V_j$ and this space is closed under adjoints, so the right side can be nonzero. By multiplicity one, the span of $[V_j,V_j]$ contains $V_1$. Products and linear combinations of rotations of $O$ thus generate all matrices. Polynomials in $S^z$ provide the spectral projections, and $S^\pm$ give the matrix units.

Express $F$ as a finite sum of such products. In each product $O_1\cdots O_k$, rotation symmetry and moment monotonicity give $\|\ad_H^j O_i\|_2\le M_n(O)^j$ for $0\le j\le n$, with value one at $j=0$. Conversion to operator norm costs at most $d^{j+1/2}$, so the multinomial Leibniz rule gives
\[
      \|\ad_H^n(O_1\cdots O_k)\|_2
                   \le d^{k/2}(kd)^n M_n(O)^n.
\]
The length and coefficients of the representation are independent of $n$. Hence $M_n(F)\le C_O M_n(O)$, proving Theorem A.

\midtitle{Example at spin 1}
For $h=aX+bX^2$, condition \eqref{eq:R} is equivalent to $a(b-a)(b+a)=0$. In the vector representation $X=P-K$ with $P$ the swap and $K=\sum_{i,j=0}^2 E_{ij}\otimes E_{ij}$. Up to a constant $h=xP+yK$ with $x=a$ and $y=b-a$. Label adjacent bonds by 1 and 2, and set $B=K_1P_2+P_2K_1-K_2P_1-P_1K_2$. Using $P^2=I$, $PK=KP=K$, $K^2=3K$ and multiplying matrix units gives
\[
 [h_1+h_2,[h_1,h_2]]=2x^2(h_2-h_1)+2y^2(x+y)(K_2-K_1)+xy(2x+y)B.
\]
Since $\mt{001}{B}{212}=1$ changes both ends, a difference of translated two-site terms cannot contribute to that entry. We obtain square-root growth on the three lines away from the origin, and maximal growth elsewhere. For the classification of interactions satisfying \eqref{eq:R} at general spin, see Lin~\cite{lin}.

%% file: qubits.tex
\noskipsection{Spin-1/2 chains in a field}\label{sec:qubits}
We prove Theorem B by first estimating individual directions and then showing that the lower bounds persist when the axis varies with the order.
\subsection{Bounds for interacting chains}
The zero-field density $h=aXX+bYY+cZZ$ satisfies $[h_{12}+h_{23},[h_{12},h_{23}]]=B_{23}-B_{12}$. Every nonzero inner commutator has three Pauli letters. The outer commutator survives precisely when one of the two overlapping pairs anticommutes. The other pair gives the identity, leaving a two-body term. Global $\pi$ rotations restrict the result to pairs of equal letters. Odd reflection parity eliminates the pair of endpoints and gives a difference of adjacent pairs. Thus Ref.~\cite{ssi} yields a regular difference-form solution with $\ck R(0)=I$ and $\ck R'(0)=h$. Put $R(u,v)=P\ck R(u-v)$.

Proposition 1 gives $M_n\lesssim\sqrt n$. If two couplings coincide, conservation of total magnetization permits a field along the remaining axis. In a joint eigenbasis the energy differences connected by a single-site observable shift by at most $2|h|$ (Appendix~\ref{app:xxz}). In zero field, cross terms between $X,Y,Z$ vanish since a coordinate-axis $\pi$ rotation reverses their sign. It suffices to prove lower bounds along the three zero-field axes.

When two zero-field couplings have equal moduli, rotate the odd sites by $\pi$ about one of those axes if necessary and permute the axes. The transformed chain conserves total magnetization. For instance, rotating odd sites about $X$ takes $XX-YY+2ZZ$ to $XX+YY-2ZZ$. We may use sufficiently long even rings at each order. Appendix~\ref{app:xxz} uses particle insertion from Lemma 3 for transverse spins and isolates a number-preserving process with $m-1$ interactions for the longitudinal spin. When all three moduli are distinct, Appendix~\ref{app:xyz} chooses two product states and reduces the changes of spin direction to the same square of moves.

For nonintegrable chains we use Lemma 2. For each coupling rank, Appendix~\ref{app:pauli} extracts a factorial by specifying letters absent under shortest propagation at $m$ separated sites. We now treat the free cases.

\subsection{Directions of measurement in free chains}
Let $H=\sum_j(aX_jX_{j+1}+bY_jY_{j+1}+hZ_j)$. Use the Jordan--Wigner transformation~\cite{lsm} on a sufficiently long open chain to define Majoranas with strings starting at the left end,
\[
 A_j=\Big(\prod_{k<j}Z_k\Big)X_j,\qquad B_j=\Big(\prod_{k<j}Z_k\Big)Y_j
\]
Then $Z_j=-\ii A_jB_j$, $X_jX_{j+1}=-\ii B_jA_{j+1}$, and $Y_jY_{j+1}=\ii A_jB_{j+1}$. Ordered products of distinct Majoranas form an orthonormal operator basis in the normalized trace.

\midtitle{Which directions have bounded growth?}
Regard occupied indices in an ordered product as particles. Commuting with a quadratic term moves a particle between its two indices if exactly one is occupied and gives zero otherwise. This is the induced one-particle action on an exterior power. Each hop has modulus twice that of its coupling. Since $Z_0$ has only two particles, the branching per step is bounded and $M_n=O(1)$.

Indeed, $[\ii\gamma_p\gamma_q,\gamma_p]=-2\ii\gamma_q$. If both letters occur the commutator vanishes. With just one, substituting this formula and restoring the index order gives precisely the exterior sign.

For $X_0,Y_0$, all negative sites are filled and either $A_0$ or $B_0$ is occupied. Only $O(\sqrt n)$ particles can reach positive sites in $n$ steps. At most two fit per site, so $k$ particles on positive sites increase the position sum by at least $k^2/4$. There are comparably many holes to the left, hence $O(\sqrt n+1)$ available edges. The sum of absolute coefficients is at most $C^n\sqrt{n!}$.

\midtitle{Transverse lower bound}
If $ab\ne0$, right hops follow two paths, $A_j,B_{j+1},A_{j+2},\ldots$ and the one starting with the opposite letter. On the path through the occupied letter at zero, move $m$ particles from $\LL$ to $\RR$. The position sum increases by $m^2$, so in $m^2$ steps only right hops occur. Particles on the other path stay put. Ordering indices by path makes the amplitudes of all shortest histories identical. The coefficient therefore has modulus at least $(2\min(|a|,|b|))^{m^2}f_m$.

For a single coupling take $b=0$. For $ah\ne0$ the single path is $\ldots,A_j,B_j,A_{j+1},B_{j+1},\ldots$, and $X_0$ fills it through $A_0$. Perform the same motion using indices along this path. Every shortest history crosses each edge the same number of times, with modulus at least $2\min(|a|,|h|)$ per step. Since $[H,X_0]=2\ii hY_0$, we have $\|\ad_H^n Y_0\|_2=\|\ad_H^{n+1}X_0\|_2/(2|h|)$, giving the same growth for $Y_0$. Parity separates $Z_0$ from transverse components. The cross term in the squared norm between $X_0$ and $Y_0$ vanishes because $H,X_0$ are real and $Y_0$ is purely imaginary.

\note{In the commuting chain $cZZ+hZ$, terms missing $O_0$ drop out at all orders. Only three sites remain, giving bounded growth in every direction. If $[H,O]\ne0$, monotonicity gives $M_n\ge M_1>0$.}

\subsection{Minimization over directions and the four cases}
The three time derivatives at order $n$ give a real symmetric $3\times3$ matrix,
\[
 G_n^{\alpha\beta}=\tau\!\left((\ad_H^n\sigma^\alpha_0)^\dagger
                       \ad_H^n\sigma^\beta_0\right),\qquad
 \rho_n=\lambda_{\min}(G_n)^{1/(2n)}
       =\min_{|\bm u|=1} M_n(\bm u\cdot\paul_0).
\]
The inner products are real because commutators of a given order are either all Hermitian or all anti-Hermitian. A change of spin basis preserves the eigenvalues. Bounding the smallest eigenvalue from below thus requires a bound common to all directions.

A commuting chain has an axis with $M_n=0$. In a noncommuting free chain, $[H,O_0]=0$ would force $O$ to commute with every Pauli matrix in a nonzero coupling and with the field, by comparing the coefficients on the two neighbors and the identity separately. This is impossible for nonscalar $O$, so compactness gives $\min M_1>0$. The $Z$ direction gives the upper bound.

In (iii) the three axes are orthogonal at zero field, and adding a longitudinal field changes $M_n$ by at most $2|h|$ uniformly. Appendix~\ref{app:pauli} gives the uniform lower bound for (iv). This proves \eqref{eq:G}.

One can also sort the $1/(2n)$ powers of all three eigenvalues. Orthogonality in the free case gives orders $(1,\sqrt n,\sqrt n)$ for noncommuting free chains and $(0,1,1)$ for nontrivial commuting chains. In (iii) and (iv) all three have the order in \eqref{eq:G}.

\midtitle{Correspondence with regular Yang--Baxter solutions}
We verify the agreement stated in Sec.~\ref{sec:intro}. The beginning of this section covers zero-field XYZ. For a commuting density $q=cZZ+h(ZI+IZ)/2$ use $\ck R(u)=e^{uq}$. The XY density $q=aXX+bYY+h(ZI+IZ)/2$ satisfies \eqref{eq:R}. Direct Pauli multiplication gives a choice of $Y$,
\[
 (4ab^2+(2a-b)h^2)XX+(4a^2b+(2b-a)h^2)YY+4abh(ZI+IZ)
\]
so sufficiency from Ref.~\cite{ssi} applies.

For XXZ in a longitudinal field start with a six-vertex solution normalized by $\ck R_0(0)=I$, $\ck R_0^\prime(0)=q_0$ for the zero-field density $q_0=J(XX+YY)+\Delta ZZ$. With $\kappa^2=4(\Delta^2-J^2)$, $s(u)=\sinh(\kappa u)/\kappa$ (equal to $u$ at $\kappa=0$), and $c(u)=\cosh(\kappa u)$, take
\[
 \ck R_0(u)=e^{-\Delta u}
 \begin{pmatrix}
 A(u)&0&0&0\\
 0&1&B(u)&0\\
 0&B(u)&1&0\\
 0&0&0&A(u)
 \end{pmatrix},\qquad
 \begin{aligned}
 A(u)&=c(u)+2\Delta s(u),\\
 B(u)&=2J s(u)
 \end{aligned}
\]
By magnetization conservation it suffices to check the braid equation on the one-particle sector. Spin reversal gives the two-particle sector. The nontrivial entries are
\[
 \begin{aligned}
 A(x+y)&=A(x)A(y)-B(x)B(y),\\
 B(x+y)A(x)&=B(y)+B(x)A(x+y)
 \end{aligned}
\]
and the same identities with $x,y$ exchanged. These are addition formulas.

This solution satisfies $[\ck R_0(u),Z_1+Z_2]=0$. Two-variable six-vertex solutions admitting a longitudinal field also occur in the classification of de Leeuw et al.~\cite{leeuw}. Here we use the commutation relation to set
\[
 \ck R(u,v)=e^{h(uZ_1-vZ_2)/2}\ck R_0(u-v)e^{h(uZ_2-vZ_1)/2}
\]
Then $\ck R(u,u)=I$ and $\partial_u\ck R(0,0)=\ck R_0'(0)+h(Z_1+Z_2)/2$.

To verify the braid equation, for $\bm u=(u_1,u_2,u_3)$ put
\[
 D(\bm u)=\exp\!\left[\frac h2\sum_{i<j}(u_j Z_i-u_i Z_j)\right]
\]
Let $s_i$ exchange adjacent parameters. By magnetization conservation the factors involving the untouched site cancel and
\[
 \ck R_{i,i+1}(u_i,u_{i+1})=D(s_i\bm u)\ck R_{0,i,i+1}(u_i-u_{i+1})D(\bm u)^{-1}
\]
Thus the intermediate $D$ factors cancel after three exchanges, leaving identical initial and final factors on both sides. Conversely, in (iv) the lower bound of Theorem B contradicts Proposition 1 and rules out every regular solution, including those of non-difference form.

%% file: consequences.tex
\noskipsection{Dynamics, spectral tails, and the cost of one bit}\label{sec:queries}
We first construct the limiting spectral measure. We then derive bounds on real-time evolution and on the high-frequency weight that determines the cost of sampling one bit. Use the normalization of Sec.~\ref{sec:results}. Uniformly bounded second moments make the finite-ring measures tight. Higher moment bounds at each fixed order ensure that every weak limit inherits all stabilized moments. The general upper bound of Lemma 2 implies divergence of $\sum_n M_n^{-1}$, so Carleman's criterion gives uniqueness. For a conserved observable the measure is concentrated at zero. The argument extends to any normalized local operator. Locality stabilizes each moment $\tau(O^\dagger\ad_H^j O)$, including odd orders, and higher even moments control absolute moments.

\input{dynamics}

\subsection{Which energy differences does a local observable connect?}
Write $W_O(\Omega)=\mu_O\{|\omega|\ge\Omega\}$. For sufficiently large $\Omega$,
\[
\begin{array}{c|c}
 M_n(O) & W_O(\Omega)\\ \hline
 O(1) & 0\\
 \Theta(\sqrt n) & \exp[-\Theta(\Omega^2)]\\
 \Theta(n/\log n) & \exp[-\Theta(\Omega\log\Omega)] .
\end{array}
\]
Bounded growth implies bounded support by the limit of the $L^p$ norms. For the two other upper bounds use Markov's inequality with $n$ a sufficiently small multiple of $\Omega^2$ or $\Omega\log\Omega$, respectively. Conversely split the moment integral at $M_n/2$ and apply Cauchy--Schwarz to the high-frequency part to obtain
\[
 W_O(M_n/2)\ge(1-2^{-2n})^2 (M_n/M_{2n})^{4n}.
\]
Taking $n$ a sufficiently large multiple of the corresponding scale makes $M_n/2\ge\Omega$ and gives the lower bounds. No density is assumed.

The lower bound on $W_O(\Omega)$ ensures weight in the union of two half-lines. It gives no guarantee of a peak in a particular narrow window. We now give a computational task for which precisely this cumulative quantity matters.

\subsection{A computational dichotomy for quantum integrability}
What does it mean, in terms of computational complexity, to say that a quantum integrable system is “solvable”? A variety of computational methods exploit the mathematical structures that make integrable systems solvable. Yet the existence of an efficient method for a particular integrable model does not by itself establish that integrability accounts for its efficiency.

Craps et al.~\cite{craps} related local conserved quantities in quantum spin chains and an upper bound on the Nielsen complexity of the evolution operator to the eigenvalues of the same matrix. Of particular interest to us is the following question about integrability and computational complexity.

\newcounter{researchquestion}
\refstepcounter{researchquestion}\label{rq:computational}
\result{Research Question \theresearchquestion. A computational dichotomy for quantum integrability}
Is there a natural computational problem, defined for both integrable and nonintegrable systems, whose computational complexity exhibits a sharp separation between the two, with the boundary coinciding with that of the quantum integrability dichotomy?

For example, consider the mixed-field Ising chain
\[
 H=\sum_j(JZ_jZ_{j+1}+fX_j+gZ_j)
\]
with fixed $J,f$ satisfying $Jf\ne0$. Is there an asymptotic difference in the cost of computing the same physical quantity between the transverse-field Ising chain ($g=0$) and the nonintegrable Ising chain at any fixed $g\ne0$? More generally, could such a difference track integrability without exception throughout an entire family of models, such as that of Theorem B?

Below we consider the problem of sampling the outcome of a local measurement after time evolution. We show that counting queries to a quantum gate specifying the elapsed time gives one affirmative answer to Research Question~\ref{rq:computational}.

\subsection{How many times must one query the phase?}
One phase query multiplies the $\ket1$ component of a qubit by $e^{\ii\theta}$. An inverse query uses $e^{-\ii\theta}$. Repeating the gate $k$ times gives phase $k\theta$. Conversely, a finite query budget bounds the frequencies of output probabilities. We compare this bound with the frequencies required by the autocorrelation.

Consider Corollary C in Sec.~\ref{sec:results}, with $T=s$, $L\ge4s$, and $\epsilon=2^{-s}$ for a positive integer $s$. Put $B=O/\|O\|_{\rm op}$ and $w=\tau(B^2)>0$. Prepare the origin in $(I+B)/d$ and the rest in the maximally mixed state. At time $T\theta$ measure the effect $(I+B)/2$ at the origin. Because $\tau(B)=0$, the cross terms vanish and the probability of the positive outcome is $p(\theta)$ of Corollary C.

Known operations and preprocessing are free. Adaptive operations are allowed and postselection is excluded. For binary distributions the error is the absolute difference of the output probabilities. The circuit must sample a bit and need not estimate its probability numerically.

Appendix~\ref{app:band} uses the degree constraint from the polynomial method~\cite{beals} applied to phases (Claim 5.3 of Ref.~\cite{mande}) and the converse idea of realizing bounded polynomials by quantum circuits~\cite{yu,wang,qsp}. Energy differences need not be integers and accuracy is promised only on $[-1,1]$. The upper bound constructs an approximation that is a valid probability on the full circle. The lower bound controls the effect of errors outside the promised interval to detect the total high-frequency weight.

\midtitle{Proof of Corollary C}
The measure $\mu_{O,L}$ is a probability measure, and the actual autocorrelation of $B$ has measure $w\mu_{O,L}$. Let $r(\eta)$ be the smallest $r\ge0$ for which the latter has mass at most $\eta$ on $|\omega|>r$. Estimate \eqref{eq:Q} of Appendix~\ref{app:band} gives
\[
        T r(16\epsilon)\le4D_s+Cs,\qquad D_s\le T r(\epsilon)+Cs .
\]
Commutators through order $s$ have stabilized on the ring. Markov's inequality gives $r(\epsilon)\le\sqrt2 M_s$. For $2n\le s$, splitting the measure and using Cauchy--Schwarz yields
\[
          M_n\le r(16\epsilon)+(16\epsilon/w)^{1/(4n)}M_{2n}.
\]
Indeed, with $r=r(16\epsilon)$ and probability measure $\mu_{O,L}$,
\[
 M_n^{2n}\le r^{2n}
       +\mu_{O,L}\{|\omega|>r\}^{1/2}M_{2n}^{2n}
       \le r^{2n}+(16\epsilon/w)^{1/2}M_{2n}^{2n}.
\]
The restriction $2n\le s$ ensures agreement with the infinite chain up to the higher moment on the right. We therefore need no uniform transfer of the infinite-chain tail estimates to finite rings.

For square-root and maximal growth, $M_{2n}/M_n$ is bounded. With $n=\lfloor\alpha s\rfloor$ for a sufficiently small fixed $\alpha>0$, the second term in the bound for $M_n$ is at most $M_n/2$ and $M_n\asymp M_s$. This gives $r(16\epsilon)\gtrsim M_s$. For $T=s$, the additive error $Cs$ in \eqref{eq:Q} is of lower order than $s M_s$. Hence $D_s/T=\Theta(M_s)$.

Even in the bounded case, if $M_1>0$, the inequality $1-\cos x\ge x^2/2-x^4/24$ gives for small fixed $t_0>0$
\[
 p(0)-p(t_0/T)\ge \frac w2\left(\frac{t_0^2 M_1^2}2-\frac{t_0^4 M_2^4}{24}\right)>0
\]
Thus for large $s$ a circuit of error $2^{-s}$ also has a probability difference bounded below by a positive constant at these two points. Its output probability is a trigonometric polynomial of degree at most $2D_s$ bounded on the full circle, with derivative $O(D_s)$. Indeed, multiplying by $z^{2D_s}$ for $z=e^{\ii\theta}$ gives a polynomial of degree at most $4D_s$, bounded by $\max(1,|z|^{4D_s})$ by the maximum principle inside and outside the circle. For $D_s\ge1$ apply Cauchy's estimate at each point of the unit circle with radius $1/(4D_s)$ and account for the derivative of the extra factor. The mean value theorem now gives $D_s/T\gtrsim1$. For $[H,O]=0$ the probability is a known constant and $D_s=0$.

Finally minimize over axes. For spin $1/2$ we have $w=1$. The uniform bounds in Theorem B(iii) and (iv) allow a common $\alpha$. In (ii), $\min M_1>0$ and $\max M_2<\infty$ allow a common $t_0$. The lower bound is therefore uniform and the $Z$ axis gives the upper bound. In (i) choose a conserved axis. This proves Corollary C.\hfill\qedsymbol

\midtitle{Why the observable is fixed}
The relation $D_s/T\asymp M_s$ can fail for a sequence of axes. Take $H=\sum_j Z_j$ and $O_s=\sqrt{1-4^{-s}}\,Z_0+2^{-s}X_0$. The total mass at frequencies $\pm2$ is $4^{-s}$, giving $M_s(O_s)=1$. Always returning the positive outcome incurs error at most $4^{-s}$, so $D_s=0$. The minimization in Corollary C used the separate uniform bounds above.

\midtitle{An example with fixed preparation and measurement}
Consider
\[
 H(\Delta,h)=\sum_j(2X_jX_{j+1}+Y_jY_{j+1}+\Delta Z_jZ_{j+1}+hZ_j)
 \tag{2}\label{eq:example}
\]
Prepare the origin spin up and all others maximally mixed. Measure $Z_0$ at time $s\theta$. Writing $C_{Z_0}(t)=\tau(Z_0(t)Z_0)$ gives probability $[1+C_{Z_0}(s\theta)]/2$ of spin up. With this fixed preparation and measurement the total query count is
\[
 D_s=\begin{cases}
  \Theta(s)&\Delta=0,\\
  \Theta(s^{3/2})&\Delta\ne0,\ h=0,\\
  \Theta(s^2/\log s)&\Delta h\ne0 .
 \end{cases}
\]
The same measurement distinguishes a noncommuting free chain, an interacting integrable chain, and a nonintegrable chain.

In the mixed-field Ising example, measuring $X_0$ gives $\Theta(s)$ at $g=0$ and $\Theta(s^2/\log s)$ at $g\ne0$. Measuring $Z_0$ already gives $\Theta(s^{3/2})$ at $g=0$, reflecting the axis dependence in the free case of Theorem B.

\subsection{Which resource separates the systems?}
Dividing by $T=s$ gives $\Theta(1)$, $\Theta(\sqrt s)$ and $\Theta(s/\log s)$. Here $s$ also counts bits of precision. We draw no conclusion about a long-time limit at fixed accuracy. Both the unknown input and the required output differ from those of full Hamiltonian simulation given oracle access to matrix entries, for example~\cite{low}.

The Hamiltonian and measurement are known. We have compared only uses of the unknown phase. Total gate count, classical running time, and the complexity of finding eigenstates remain separate questions. The upper bound from a regular Yang--Baxter solution extends to arbitrary finite local dimension. The scope of the converse beyond our two families remains open.

%% file: dynamics.tex
\subsection{Consecutive norm ratios and real-time Krylov complexity}
\result{Corollary D. Ratios of nested-commutator norms}
For $\|O\|_2=1$ and $[H,O]\ne0$, put $A_n=\|\ad_H^n O\|_2=M_n^n$ with $A_0=1$, and $r_n=A_n/A_{n-1}$. Then
\[
 M_n\le r_n\le (A_{2n}/A_n)^{1/n}=M_{2n}^2/M_n .
\]
Thus for a fixed nonconserved single-site observable in Theorems A and B, $r_n$ has the same order as $M_n$, namely one, $\sqrt n$, or $n/\log n$. This is uniform in the axis in Theorem B(iii) and (iv).

\begin{proof}
Cauchy--Schwarz in the spectral integral gives $A_n^2\le A_{n-1}A_{n+1}$. Hence $r_n$ is nondecreasing and lies between the geometric means of the first $n$ ratios and of the next $n$ ratios. In all three cases $M_{2n}\lesssim M_n$.
\end{proof}
This ratio is the quantity studied in Fig.~14 of Ref.~\cite{wgs} and, with a shift of one in the index, Eq.~(10) of Ref.~\cite{de}. It differs from a Lanczos coefficient, which involves orthogonalization at every step.

\result{Corollary E. Krylov complexity in regular Yang--Baxter integrable chains}
Fix a normalized local operator $O$ on the infinite chain. Orthonormalize $1,\omega,\omega^2,\ldots$ in $L^2(\mu_O)$ to obtain polynomials $p_j$. These are the spectral representatives of the Krylov basis generated by $O,\ad_H O,\ldots$ in operator space. For real $t$, define the amplitudes and Krylov complexity~\cite{parker,cao} by
\[
 \varphi_j(t)=\langle p_j,e^{\ii t\omega}\rangle_{L^2(\mu_O)},\qquad
 K_O(t)=\sum_{j\ge0}j|\varphi_j(t)|^2
\]
Stop the sum at the last basis vector if the basis is finite. Under the hypotheses of Proposition 1, $K_O(t)\le C'_O t^2$ for all real $t$.

\begin{proof}
Let $P_m$ be the orthogonal projection onto polynomials of degree less than $m$. Bound the best approximation error by the Taylor approximation error. The integral remainder for the exponential on the real axis and Proposition 1 give
\[
 \|(1-P_m)e^{\ii t\omega}\|_2
 \le \frac{|t|^m A_m}{m!}
 \le C_O\frac{(B|t|)^m}{\sqrt{m!}} .
\]
where the norm is in $L^2(\mu_O)$. The bound tends to zero as $m\to\infty$, so the evolved vector lies in the closed span of the basis. The same estimate identifies this vector with the actual time evolution. For fixed $m$ the operator Taylor polynomial is common to all sufficiently long rings. The finite-ring remainder satisfies the same bound by norm preservation at real times and Proposition 1. Embed each finite interval into the infinite chain, take the ring length large at fixed $m$, then let $m\to\infty$.

Exchanging the nonnegative sums gives
\[
 K_O(t)=\sum_{m\ge1}\|(1-P_m)e^{\ii t\omega}\|_2^2
 \le \sum_{m\ge1}\min\{1,C_O^2(B^2t^2)^m/m!\}.
\]
For $|t|\le1$ this is bounded by $C_O^2(e^{B^2 t^2}-1)=O(t^2)$. For $|t|>1$, the terms with $m\ge 2eB^2 t^2$ are at most $C_O^2 2^{-m}$ by $m!\ge(m/e)^m$. There are only $O(t^2)$ remaining terms.
\end{proof}

Quadratic growth is attained. For the autocorrelation $e^{-at^2}$ of Sec.~\ref{sec:prior}, $\omega/\sqrt{2a}$ is standard normal. In the Hermite generating function $e^{xu-u^2/2}=\sum_{j\ge0}\mathrm{He}_j(x)u^j/j!$, put $x=\omega/\sqrt{2a}$ and $u=\ii t\sqrt{2a}$. Since $\mathrm{He}_j/\sqrt{j!}$ are orthonormal, $|\varphi_j(t)|^2=e^{-2at^2}(2at^2)^j/j!$ and $K_O(t)=2at^2$. Corollary E gives only an upper bound in general.

%% file: discussion.tex
\noskipsection{Discussion}\label{sec:discussion}
We have shown that the quantum integrability dichotomy also manifests itself in operator growth. In reflection-symmetric spin-$1/2$ chains and isotropic chains of arbitrary spin, three properties yield exactly the same classification of integrable and nonintegrable systems. These are the existence of a regular solution of the Yang--Baxter equation generating the Hamiltonian, the existence of nontrivial local conserved quantities, and the suppression of operator growth.

Remarkably, this classification requires no search for an observable tailored to each Hamiltonian. For example, the autocorrelation function of the $z$ component of the spin at the origin alone reveals whether the system possesses nontrivial local conserved quantities. A single site suffices for the measurement, although successive time derivatives probe increasingly distant interactions. This result alone does not imply that finitely many derivatives suffice to decide integrability.

For isotropic chains of arbitrary spin, the Reshetikhin condition explains this correspondence. When the condition holds, the existence of a regular solution of the Yang--Baxter equation gives the square-root upper bound on operator growth. When it fails, one additional commutator can produce a component absent under shortest propagation. Repeating this component at well-separated locations yields the maximal growth rate allowed in one dimension. It is striking that the same three-site condition emerges from two different proofs on the integrable and nonintegrable sides.

In reflection-symmetric spin-$1/2$ chains, minimizing the growth rate over single-site observables further distinguishes commuting, noncommuting free, and interacting integrable systems. In a free chain, even single-site spin components can exhibit qualitatively different growth depending on whether the Jordan--Wigner transformation maps them to a product of finitely many fermion operators or to a semi-infinite string. Thus the distinctions one can draw among integrable systems depend on the class of observables considered.

Our results also constrain real-time Krylov complexity. The relation between integrability and the long-time saturation value of Krylov complexity in finite systems has been studied, including its dependence on the initial operator~\cite{rab,esp,multi}. Corollary E shows that, with the thermodynamic limit taken first, Krylov complexity grows at most quadratically in time in any regular Yang--Baxter integrable system. For nonintegrable systems we have yet to derive a lower bound on the growth of Krylov complexity from our moment lower bounds. Whether the quantum integrability dichotomy extends to real-time Krylov complexity is an interesting open question. Another question concerns the relation between the number of distinct Pauli strings in a nested commutator~\cite{strings} and the sum of squared coefficients studied here.

\midtitle{How general is the quantum integrability dichotomy?}
It is natural to ask whether the dichotomy established here extends to more general quantum spin chains.

Even the relation between integrability defined through the Yang--Baxter equation and integrability defined through local conserved quantities remains poorly understood for general quantum spin chains. Does the existence of one nontrivial local conserved quantity imply that there are infinitely many independent ones? What mathematical structures make such systems solvable? These questions remain open in general. Determining the scope of the quantum integrability dichotomy will therefore require progress on these questions alongside the study of operator growth.

For operator growth, Proposition 1 already gives the square-root upper bound for regular Yang--Baxter integrable systems in arbitrary finite local dimension. Extending the lower bound on the nonintegrable side presents several difficulties. For instance, the proof of Theorem A uses both the spanning properties of matrices on the auxiliary space describing shortest propagation and the multiplicity-one decomposition into irreducible representations under rotations. Moreover, consider grouping two independent chains into a single chain by pairing their degrees of freedom at each site. The dynamics of an observable acting on only one chain is insensitive to the integrability of the other. For more general families of models, suitable conditions on the observables will therefore also be needed.

Conversely, the study of operator growth may offer new clues to the relation between the mathematical structures underlying exact solvability and local conserved quantities.

\midtitle{The computational dichotomy for quantum integrability}
Research Question~\ref{rq:computational} also requires a better understanding of integrability itself if we are to investigate a separation in computational complexity across more general families of models.

Even within families for which the classification of integrable and nonintegrable systems is already known, however, we do not consider our answer to Research Question~\ref{rq:computational} fully satisfactory.

In Corollary C we established a rigorous separation between integrable and nonintegrable systems in the quantum query complexity of sampling the outcome of a single-site measurement after time evolution. In this problem, however, the Hamiltonian is known, and any amount of preprocessing to determine its dynamics is free. Our result therefore gives limited insight into the question that originally motivated us. How much easier do the mathematical structures underlying integrability make it to compute physical quantities?

\keypoint{We expect the computational advantage conferred by quantum integrability to manifest itself in a more fundamental way than we have shown here.} Identifying computational problems that capture such an advantage and proving a separation in computational complexity between integrable and nonintegrable systems remain important goals for future research.

\midtitle{Human and AI contributions}
This work began with the question of what computational advantages quantum integrable systems might have over nonintegrable ones (Research Question~\ref{rq:computational}). In pursuing this question with ChatGPT Astra6.3, the human contributor, Mizuki Sanatani, came to focus on the quantum integrability dichotomy in operator growth.

AI derived the mathematical results, developed the proofs, reviewed the literature, drafted the manuscript, and wrote and ran code to check finite systems. AI agents also conducted an adversarial review independently of the construction of the proofs. The human contributor formulated the research question and criteria for evaluating the results, guided the research, assessed the findings, and provided guidance on the organization and presentation of the paper.

At the time of writing, the human contributor has not verified the proofs. Sanatani has, however, read the outlines of the main proofs and finds the central ideas relatively clear. After working through and verifying the proofs, Sanatani may rewrite the paper to make it easier to follow.

%% file: ybe.tex
\section{Forward and inverse transfer matrices}\label{app:ybe}
\bars{The proof of Proposition 1 has two parts. First we determine to what order the inverse of a transfer matrix on a ring can be treated locally. Then we count the rows needed to extract the desired derivative. In the first part the total degree $n$ and row count $k$ are independent. In the second we obtain $k^2\le n$.}
\subsection{Contracting forward and inverse rows together}
Assume finite local dimension, ordinary tensor products, and a two-variable Yang--Baxter solution $R(u,v)$ holomorphic near the origin with $R(0,0)=P$ the swap. With auxiliary leg $a$ order the factors by increasing site number,
\[
 t_L(z)=\Tr_a R_{a1}(z,0)\cdots R_{aL}(z,0),\qquad
 \ck t_L(z)=t_L(0)^{-1}t_L(z),\quad H_L=\ck t'_L(0)=H_L^\dagger .
\]
The Yang--Baxter equation (YBE) interchanges two rows. Indeed, $R(x,y)$ between their auxiliary legs is invertible near the origin, and passing it from left to right exchanges the rows. Cyclicity in the auxiliary trace gives $[t_L(x),t_L(y)]=0$. Set $G(z)=\Ad_{\ck t_L(z)}$ with $G(0)=I$ and $G'(0)=\ad_{H_L}$. For a fixed local operator $O$ of width $D$ consider $k$ rows of each orientation,
\[
 F_k=\Big\langle O,\prod_{j=1}^kG(x_j)\prod_{i=1}^kG(y_i)^{-1} O\Big\rangle_\tau
\]
where $\Ad_B(A)=BAB^{-1}$. First commute the rows and cancel the shifts,
\[
 \prod_jG(x_j)\prod_iG(y_i)^{-1}
 =\prod_iG(y_i)^{-1}\prod_jG(x_j)
 =\prod_i\Ad_{t_L(y_i)^{-1}}\prod_j\Ad_{t_L(x_j)} .
\]
In the contraction below we use this order, with inverse rows on the left. We seek a length-independent holomorphic replacement for $F_k$ to the required finite order. More precisely, for $L-D\ge k(n+1)$ we construct $\widetilde F_k$ agreeing with $F_k$ through total degree $n$ and satisfying
\[
             |\widetilde F_k|\le \|O\|_2^2 c^{k^2+2kD} \tag{A1}\label{eq:fold}
\]
on a fixed polydisc of radius $\rho$. Only the local matrix $R$ enters $c,\rho$.

\midtitle{Folding a row}
On a single-site operator space put $\ket0=I$ and $\bra0=\tr$, the normalized trace. The map $\rr=\Ad_R$ preserves both the two-leg vacuum and its dual. Multiplying the $\rr$ maps along a forward row and taking the ordinary trace over the auxiliary \emph{operator space} gives $A\mapsto t_L A\bar t_L$. Here $\bar t_L$ is the auxiliary trace of the inverse local matrices in reverse order. The indices for multiplication from the left and right close independently. Explicitly write $T=R_{a1}\cdots R_{aL}=\sum E_{ij}\otimes T_{ij}$ and $T^{-1}=\sum E_{ij}\otimes\bar T_{ij}$. Summing the $E_{ij}$ component of $\Ad_T(E_{ij}\otimes A)$ over $i,j$ gives
\[
 \sum_{i,j}T_{ii}A\bar T_{jj}=t_L A\bar t_L .
\]
At this stage we have inverted the row product $T$ before taking the auxiliary trace. We must still relate $\bar t_L$ to the inverse after tracing.

Take $A=I$. An identity on the auxiliary leg passes through each fresh identity site unchanged. Modulo the auxiliary identity line the local crossing vanishes at the origin, since the swap brings in the identity from the fresh site. The quotient-to-quotient block is therefore $O(z)$. A contribution from that block around the ring requires degree at least $L$, giving $t_L\bar t_L=I+O(z^L)$. Since $t_L(0)$ is an invertible shift, $\bar t_L=t_L^{-1}+O(z^L)$. Starting instead with $T^{-1}$ yields $\bar t_L A t_L$. Both orientations are thus correct through total degree $n<L$. Here $O(z^L)$ records only vanishing of lower coefficients at the origin.

\midtitle{A single crossing}
For a physical leg $p$, a forward leg $v$, and an inverse leg $u$, set
\[
 M=\rr_{vp}(x,0),\quad N=\rr_{up}(y,0)^{-1},\quad W=\rr_{vu}(x,y).
\]
The YBE gives $WMN^{-1}=N^{-1}MW$ and hence $NWM=MWN$. We need no identification of an inverse row with a row at a negative parameter.
\note{We do not complex conjugate the parameters. In this orientation the linear coefficient of $\ck R$ acts on the pair $(j+1,j)$. This distinction disappears for reflection-symmetric densities.}

\subsection{Removing an identity interval at quadratic cost in the row count}
Group the forward legs as $V=(v_j)$ and the inverse legs as $U=(u_i)$. Write
\[
 M_p=\prod_j\rr_{v_jp}(x_j,0),\quad N_p=\prod_i\rr_{u_ip}(y_i,0)^{-1},
 \quad W=\prod_i\prod_j\rr_{v_j u_i}(x_j,y_i).
\]
All index products are in increasing order. The forward rows group into $M_1\cdots M_L$ and the inverse rows into $N_L\cdots N_1$. Passing through the crossings in order $i=k,\ldots,1$ and increasing $j$ gives $N_pWM_p=M_pWN_p$. Indeed, for fixed $i$ write $W_i=\prod_j\rr_{v_j u_i}$ and $N^{(i)}=\rr_{u_i p}^{-1}$. Applying the single-crossing relation for each $j$ yields $N^{(i)} W_i M_p=M_p W_i N^{(i)}$, and $N^{(i)}$ commutes with $W_{i'}$ for $i'\ne i$.

\midtitle{After $k$ columns at the origin}
A column with identity input and output updates the map $Z:V\to U$ across a cut. Define
\[
 E(Z)={}_p\!\bra0 N_p Z M_p\ket0_p,\qquad
 \ell(Z)={}_U\!\bra0 Z\ket0_V,\qquad
 C={}_V\!\bra0 W\ket0_U .
\]
Leg labels also denote their operator spaces. Since $M_p$ preserves the vacuum ket and $N_p$ preserves the vacuum bra, $\ell E=\ell$. Passing the rows through in $E(C)$ removes $M_p$ on the left and $N_p$ on the right, giving $E(C)=C$. As $\ell(C)=1$, the map $\Pi=C\ell$ is a rank-one projection.

\begin{center}
\begin{tikzpicture}[x=1cm,y=.77cm,>=stealth]
\foreach \x/\first/\third/\a/\b in {0/N/M/1/3,7/M/N/3/1}{
\begin{scope}[shift={(\x,0)}]
\draw[thick,->,navy] (4.2,0)--(-.2,0);
\draw[thick,->,teal] (4.2,1)--(-.2,1);
\draw[thick,->,redink] (4.2,-1)--(-.2,-1);
\draw[navy,fill=white,thick] (1.72,-1.24) rectangle (2.28,1.24);
\node[navy,fill=white] at (2,0) {$W$};
\draw[thick,teal,fill=white] (\b-.26,-.25) rectangle (\b+.26,1.25);
\draw[thick,redink,fill=white] (\a-.26,-1.25) rectangle (\a+.26,.25);
\node[teal] at (\b,.5) {$M_p$};
\node[redink] at (\a,-.5) {$N_p$};
\node[teal] at (-.55,1) {$0$};
\node[redink] at (4.55,-1) {$0$};
\node[navy] at (-.55,0) {$0$};
\node[navy] at (4.55,0) {$0$};
\node[teal] at (4.55,1) {$V$};
\node[redink] at (-.55,-1) {$U$};
\end{scope}}
\node at (5.5,0) {$=$};
\end{tikzpicture}
\end{center}
\note{Read from right to left. The top line represents the forward legs, the middle the physical leg, and the bottom the inverse legs. The crossing $W$ acts only on the top and bottom lines. The left diagram is $E(C)$. On the right, $M_p$ at the left end and $N_p$ at the right end each meet two vacua and drop out, leaving $C$.}

Using the vacuum as basis element zero, the swaps at the origin give
\[
 (E_0 Z)_{\bm a;\bm b}=\delta_{a_k b_1}
          Z_{0,a_1,\ldots,a_{k-1}; b_2,\ldots,b_k,0}.
\]
After $k$ iterations this becomes
\[
 (E_0^k Z)_{\bm a;\bm b}
      =\bigg(\prod_{i=1}^k\delta_{a_{k+1-i},b_i}\bigg)\ell(Z).
\]
The image is one-dimensional. Since $C(0)$ is fixed and $\ell(C(0))=1$, we have $E_0^k=\Pi(0)$. Thus $(E-\Pi)^k$ has zero constant term. As $E\Pi=\Pi E=\Pi$, we have $E^q-\Pi=(E-\Pi)^q$ for $q\ge1$. Every $k$ powers increase the minimum total degree by at least one. Consequently for $L-D\ge k(n+1)$, $E^{L-D}$ agrees with $\Pi$ through total degree $n$.

\midtitle{Estimate on complex circles}
Closing both sets of auxiliary legs on a ring amounts to tracing the full update on the space of maps across the cut. Indeed identifying the initial and final matrix-unit indices of $Z$ and summing gives precisely the two closed index sums for $U,V$. Denote the update on the $D$ columns carrying $O$ by $E_O$. Then $\Tr(E_O C\ell)=\ell(E_O(C))$. Replacing the exterior by $\Pi$ leaves
\[
 {}_U\!\bra0\bra O N_D\cdots N_1\,C\,M_1\cdots M_D\ket O\ket0_V .
\]
Bound the norms of $\rr$ and its inverse by $c\ge1$ on a sufficiently small fixed polydisc of radius $\rho$. This holomorphic function $\widetilde F_k$ has modulus at most $\|O\|_2^2 c^{k^2+2kD}$, with no additional trace factor from the auxiliary dimensions. This proves \eqref{eq:fold}.
\note{The replacement is an identity at the required orders. It requires no infinite-length limit at fixed complex parameters. We next extract the desired derivative with only $k^2\le n$ crossings.}

\subsection{Particle motion and the square root of a factorial}
The coefficients of $G(z)=\sum_{j\ge0}G_jz^j$ commute, with $G_0=I$ and $G_1=\ad_{H_L}$. We need only $G_1^n$. The following particles on a half-line form an auxiliary system for coefficient extraction. No free-particle description of the spin chain is assumed.

\midtitle{Filling the first $n$ sites}
On the nonnegative integers let $r$ be the right shift and $r^\dagger$ the left shift. On the $n$th exterior power, let $T_j$ sum the one-particle actions of $r^j$ on the individual factors. Put $T=T_1$ and $S=T^\dagger$. Start from $\ket{\Omega}=\ket0\wedge\cdots\wedge\ket{n-1}$ and call the increase in the position sum the weight.

On one particle $[r^\dagger,r^j]=\ket{j-1}\bra0$. Thus on configurations of weight at most $n-j$,
\[
                         [S,T_j]=\begin{cases}I&j=1,\\0&j\ge2.\end{cases}
\]
Indeed emptying position $j-1$ takes at least $n-j+1$ steps. For $j=1$ position zero is occupied, and for $j\ge2$ the target is occupied. Therefore $ST^k\ket\Omega=kT^{k-1}\ket\Omega$ for $1\le k\le n$, and
\[
                            \boxed{\|T^n\ket\Omega\|^2=n!}. \tag{Y1}\label{eq:Y1}
\]

\midtitle{Extracting only the linear coefficient}
Write $\log G(z)=\sum_{j\ge1}Q_jz^j$. Let $\Gamma(G(r))$ apply the one-particle matrix $G(r)$ simultaneously to all factors. Take exterior products over the commutative coefficient ring and work formally by weight. For right moves up to weight $n$ we can truncate the single-particle space at position $2n-1$. Differentiating $\Gamma(e^{tA})$ introduces the sum of actions of $A$ on individual factors. Taking $A=\sum_{j\ge1}r^j Q_j$ and exponentiating formally to $t=1$ gives
\[
 \Gamma(G(r))=\exp\!\left(\sum_{j\ge1} T_j Q_j\right),\qquad
 \boxed{\ \langle T^n\Omega|\Gamma(G(r))|\Omega\rangle=G_1^n\ }. \tag{Y2}\label{eq:Y2}
\]
Only terms of weight $n$ survive in the matrix element. Passing $S$ through from the left removes a single $T_1$ by the commutation relation above, which applies because the weight to the right of each $T_j$ is at most $n-j$. Only $T_1^n Q_1^n/n!$ permits $n$ removals. Now use $Q_1=G_1$ and \eqref{eq:Y1} to get \eqref{eq:Y2}.
\note{The entries of $T^n\ket\Omega$ count standard Young tableaux in the usual Schur expansion. Here the sum-of-squares identity \eqref{eq:Y1} (Corollary 3.9 of Stanley~\cite{stanley}) follows just from the one-particle boundary commutator.}

\subsection{How many rows of each orientation suffice?}
Let $k$ particles in a weight-$n$ configuration $Y$ lie beyond the original right edge. The minimum motion moves the last $k$ particles by $k$ steps each, so $k^2\le n$. For instance, the holes and particles for $n=6$, $k=2$ may look as follows.
\[
\begin{array}{c|cccccc|cccc}
 \text{position} &0&1&2&3&4&5&6&7&8&9\\ \hline
 \Omega &\bullet&\bullet&\bullet&\bullet&\bullet&\bullet&\circ&\circ&\circ&\circ\\
 Y &\bullet&\bullet&\bullet&\color{teal}\circ&\bullet&\color{teal}\circ&
 \color{teal}\bullet&\circ&\color{teal}\bullet&\circ
\end{array}
\]
\midtitle{One hole and one particle}
Each entry of $\Gamma(G(r))\ket\Omega$ is a minor of $(G_{i-j})_{i\ge0,\,0\le j<n}$, with negative subscripts giving zero. The top $n$ rows form a lower triangular matrix with diagonal $I$. Multiplying on the right by its inverse leaves each maximal minor unchanged. Put $\widetilde G_j=[z^j]G(z)^{-1}$. The new entry at row $n+a$ and hole column $n-1-b$ is
\[
 \sum_{r=0}^b G_{a+1+b-r}\widetilde G_r
   =[x^a y^b]\frac{G(x)G(y)^{-1}}{x-y},\qquad |y|<|x|.
\]
Here we expanded the reciprocal denominator as $\sum_{j\ge0}y^j x^{-j-1}$. Since the top $n$ rows now form the identity, only a minor of size $k$ remains. Expanding the determinant and pairing the resulting operator applied to $O$ with $O$ gives, up to sign,
\[
 [\bm x^{\bm a}\bm y^{\bm b}]\det\!\left(\frac1{x_i-y_j}\right)F_k ,
       \qquad \sum_i(a_i+b_i+1)=n.
\]
Here $F_k$ is the function defined at the start of this appendix. In every permutation each $G(x_i)$ and $G(y_j)^{-1}$ occurs once. Commutativity allows us to factor out their product before taking the inner product. The determinant has degree $-k$, so the formula uses only total degree $n$ of $F_k$.

\midtitle{Completing the estimate}
Choose $L\ge D+\lceil\sqrt n\rceil(n+1)$ for all $k\le\sqrt n$ at once. On $|x_i|=\rho$, $|y_j|=\rho/2$, Cauchy's estimate with $\widetilde F_k$ from \eqref{eq:fold} bounds the coefficient by $\|O\|_2^2 k!(2/\rho)^n c^{k^2+2kD}\le C_O B^n$, since $\log(k!)\le k^2\le n$. There are at most $\binom{2n}n$ configurations. Equations \eqref{eq:Y1}, \eqref{eq:Y2} and Cauchy--Schwarz therefore give $|\langle O,\ad_H^n O\rangle_\tau|\le C_O B_1^n\sqrt{n!}$.

For $n=2j$ the left side is $\|\ad_H^j O\|_2^2$. Using $(2j)!\le4^j(j!)^2$ and the support width $D+2j$ gives $\|\ad_H^j O\|\le C'_O B_2^j\sqrt{j!}$ even in operator norm. We needed the large ring only to compute coefficients. Once the commutator stabilizes, tensoring with identities preserves its operator norm. The bound thus holds for every $L>D+2j$.\hfill\qedsymbol

%% file: converse.tex
\clearpage
\section{From shortest propagation to a three-site identity}\label{app:reverse}
\result{Lemma B.1. A converse from shortest propagation}
Under the hypotheses of Theorem A, suppose \eqref{eq:R} fails. For every fixed single-site observable $O$, condition \eqref{eq:N1} holds with $p=R=O(m)$.

We examine which linear relations between the matrix products describing shortest propagation break under one additional step. If even one breaks, repeating the same relation at separated locations gives a factorial. If all survive, the extra step is a difference of neighboring contributions. We convert this difference into the three-site identity. We state the linear algebra assumptions separately to make clear where isotropy enters.

\subsection{Linear relations of shortest propagation}
As in Lemma 2 let $\{A,B\}=-\ii[A,B]$. Take a reflection-symmetric Hermitian density. In a basis $S_i$ of traceless Hermitian matrices orthonormal for the normalized trace, write, up to a scalar,
\[
 h=v+\tfrac12(b\otimes I+I\otimes b),\qquad
 v=\sum J_{ij}S_i\otimes S_j,\quad J=J^{\mathsf T}.
\]
Let $\bg$ be the real inner product space of traceless single-site Hermitian matrices and $W=\operatorname{ran}J$. Assume that only zero in $\bg$ commutes with every element of $W$. We verify this and the next assumption (I) for isotropic chains at the end of this appendix.

\midtitle{Representing one step by a matrix}
A letter $a$ is any single-site Hermitian matrix and specifies the functional $\tr(a\,\cdot)$. Write $L_a=\{a,\cdot\}$ on $\bg$. Extending the leading operator $x$ one step to the right and reading $a$ on its old site gives the new leading operator
\[
 (\tr\otimes\id)\big[(a\otimes I)\{v,x\otimes I\}\big]
                  \quad\longleftrightarrow\quad x^{\mathsf T}L_a J.
\]
in row-vector notation. Indeed its $j$th component is $\sum_i J_{ij}\tr(a\{S_i,x\})=\sum_i J_{ij}\tr(x\{a,S_i\})$. After one step the leading operator lies in $W$. With $P_W$ the orthogonal projection write $A_a=P_W L_a J|_W$ and $A(w)=A_{a_1}\cdots A_{a_r}$. We extend this notation to linear combinations of words of a common length $q$, that is, elements of the $q$th tensor power of the letter space. Thus $A$ is linear at each length. We need a stronger property than spanning by products of mixed lengths,
\[
 \boxed{\quad\text{For some fixed length }\ell\ge1\text{ the products } \{A(w): |w|=\ell\}
                     \text{ span }\End(W)\text{.}\quad} \tag{I}
\]
For $\kk^R O_0$ to reach $R$ requires $R$ consecutive right extensions. Thus for $p=R$ in \eqref{eq:N1} these products describe the interior exactly and $\|U\|_2\le C^{R+1}$.

\midtitle{Can a single step create a missing component?}
Set $\cl=\sum_i A_{S_i}\otimes S_i$ and define on two physical letters
\[
 B(a,c)=\tr_{12}\big[(a\otimes c)\{2h_{12},\cl_1\cl_2\}\big]
\]
The product $\cl_1\cl_2$ is matrix multiplication on the auxiliary indices and a tensor product on the physical legs. Define $D(w)$ by replacing one adjacent pair in $A(w)$ by $B$, summing over all positions and extending linearly. The factor two simplifies a four-site identity below.

\bars{For example, $D(abc)=B(a,b)A_c+A_aB(b,c)$. Even if an individual $A(abc)$ is nonzero, several words may obey a linear relation. We ask whether $D$ preserves that relation. The identity is an allowed letter. Although $A_I=0$, $B(I,c)$ need not vanish.}
\note{We use $I$ for the identity on each space, $\tr$ for normalized traces, and $\Tr$ for ordinary traces. Auxiliary matrix products follow increasing site number.}

\subsection{Repeating a missing component at separated locations}
By (I) choose a linear combination $z$ of length $\ell$ with $A(z)=I$. Put a copy on either side of $w$ and set
\[
                         Z(w)=D(z\,w\,z)
\]
Again extend linearly at fixed length. The two margins allow the extra step to cross either boundary of the central word.

\bars{\keypoint{Detection principle.} If some linear combination $w$ of words of equal length satisfies $A(w)=0$ and $Z(w)\ne0$, then every nonscalar single-site observable has maximal growth.}

\begin{center}
\begin{tikzpicture}[x=1.02cm,y=1cm]
\foreach \i in {0,5.5}{
  \foreach \j/\l/\col in {0/z/soft,1/w/teal!22,2/z/soft,3/r/redink!13}{
    \filldraw[draw=white,fill=\col] (\i+\j,0) rectangle ++(1,.62);
    \node at (\i+\j+.5,.31) {$\l$};}
  \draw[thick,teal] (\i,-.08)--++(0,-.12)--++(3,0)--++(0,.12);
  \node[teal] at (\i+1.5,-.51) {$M/2$};
  \node[redink] at (\i+3.5,-.49) {$E_{ji}$};
  \draw[->,thick,teal] (\i+1.5,1.1)--(\i+1.5,.68);}
\node at (4.75,.3) {$\cdots$};
\end{tikzpicture}
\end{center}
\note{Each box represents a linear combination of words of fixed length. Each arrow selects a bond touching $w$, possibly across either boundary. The two copies of $z$ include these boundary terms.}

\midtitle{Proof}
In $U=\{O_R,\kk^R O_0\}$ we can choose the first letter $a$ to give a nonzero row $u=O^{\mathsf T}L_aJ$ and the final letter $c$ to give a nonzero column $v_*$ representing $x\mapsto\tr(c\{O,x\})$ on $W$. Both assertions express the fact that $O$ does not commute with all of $W$.

Let $M_{ij}$ be a nonzero entry of $M=Z(w)$. Take the matrix unit $E_{ji}$ and two matrices sending $u$ to $e_i^{\mathsf T}$ by right multiplication and $v_*$ to $e_i$ by left multiplication. By (I) all three are represented by linear combinations of length $\ell$. Between the two endpoint matrices place
\[
                (\,z\,w\,z\,r\,)^m,\qquad A(r)=E_{ji}
\]
Let $R$ count the length up to and including the last matrix, starting with $a$, and read $c$ at site $R$. Then $R=O(m)$.

Apply this test to $\kk^m U$. If any $w$ is untouched, all operations can be pulled outside its contraction and $A(w)=0$ kills the term. No bond reaches two copies. Hence each copy requires exactly one step and the steps have disjoint supports. The local sum for each copy is $M/2$. Terms confined to a margin vanish by $A(w)=0$. The value of the test is therefore
\[
             \frac{m!}{2^m}\, e_i^{\mathsf T}(M E_{ji})^m e_i
                         =m!(M_{ij}/2)^m .
\]
Indeed, $e_i^{\mathsf T}ME_{ji}=M_{ij}e_i^{\mathsf T}$, and for any fixed choice of the $m$ bonds there are $m!$ orders. Since the blocks have fixed length, the normalized Hilbert--Schmidt norm of the test grows at most exponentially in $m$. Cauchy--Schwarz now gives \eqref{eq:N1}.

\midtitle{Reading the argument in reverse}
If growth falls short of maximal, then $\ker A\subseteq\ker Z$ at every length. Thus two linear combinations of the same length representing the same matrix also give the same $Z$. In fact, with $\ell\ge2$ we use only the lengths $2\ell,4\ell,2\ell+1$.
\note{The same matrix unit returns the index to its initial value each time. This avoids any spectral condition on $M$, which may even be nilpotent. The linear combinations of letters enter only the contractions in the proof.}

\subsection{When every linear relation survives}
\result{Lemma B.2. From linear relations to a local difference}
Assume (I) with $\ell\ge2$. If $\ker A\subseteq\ker Z$ at each of $2\ell,4\ell,2\ell+1$, there exists a linear matrix-valued map $X$ such that
\[
                 B(a,c)= X(a)A_c-A_a X(c). \tag{N2}\label{eq:N2}
\]
This form telescopes on summing over bonds. To prove it is forced, put $n=2\ell$. At lengths $n,2n,n+1$ the hypothesis makes $Z$ factor through $A$ by a linear map on its image.

\midtitle{Splitting a change on two letters}
Write $Z(a)=l(a)+r(a)$ where $l(a)=D(za)$ and $r(a)=D(az)$ collect replacements within $za$ and $az$. For words $u=u'a$ and $v=cv'$,
\[
 Z(uv)-Z(u)A(v)-A(u)Z(v)
   =A(u')\,[B(a,c)-r(a)A_c-A_a l(c)]\,A(v'). \tag{N3}\label{eq:N3}
\]
Internal replacements in $u$ and $v$ cancel, leaving the new central bond and contributions from the two removed margins.

Take $u,v$ of length $n$. The left side depends only on $A(u),A(v)$. By (I) represent the same two matrices by $u_0 z$ and $zv_0$ with $u_0,v_0$ of length $\ell$. The right side thus has the form $A(u)C A(v)$, where $C$ is the right side of \eqref{eq:N3} evaluated on $u=v=z$. Explicitly,
\[
 Z(uv)-Z(u)A(v)-A(u)Z(v)
 =A(u_0)\big[Z(zz)-2Z(z)\big]A(v_0),\qquad C=Z(zz)-2Z(z).
\]
We used $A(u_0)=A(u)$ and $A(v_0)=A(v)$.

Property (I) holds at every length at least $\ell$. A nonzero common kernel of the single-letter matrices would be killed by every length-$\ell$ product, contrary to (I). Their rows therefore span the dual space, and products of arbitrary matrices followed by single-letter matrices again span all matrices. The same reasoning applies to columns.

Thus in \eqref{eq:N3} we may choose $u',v'$ of length $n-1$ with $A(u')=A(v')=I$. The length-$n$ words $u=u'a,v=cv'$ represent $A_a,A_c$. By the comparison just made,
\[
          B(a,c)-r(a)A_c-A_a l(c)=A_a C A_c
\]
This reduces the information from long words to two letters.

Set $T(w)=Z(w)+A(w)C$. The two-letter identity now gives a product rule at all positive lengths,
\[
              T(uv)=T(u)A(v)+A(u)T(v).
\]

\midtitle{The remaining freedom is a similarity transformation and a scalar}
At the three specified lengths $j$ write $T(w)=F_j(A(w))$. Substituting $I$ in $F_{2n}(UV)=F_n(U)V+UF_n(V)$ in either position gives $F_n(I)=c_0 I$. Then $d=F_n-c_0\,\id$ is a derivation. Indeed, substituting $F_{2n}(U)=F_n(U)+c_0 U$ back gives $d(UV)=d(U)V+Ud(V)$. Here $\id$ denotes the identity map on matrices. Matrix units give $d(U)=[Y,U]$ for $Y=\sum_i d(E_{i1})E_{1i}$.

To see this, multiply $d(UE_{i1})=d(U)E_{i1}+Ud(E_{i1})$ on the right by $E_{1i}$ and sum. The left side becomes $YU$ and the right side $d(U)+UY$.

Put $G=F_{n+1}-d-c_0\,\id$. Appending one letter on either side gives $G(UA_a)=UG(A_a)$, $G(A_a U)=G(A_a)U$ and $G(A_a)=T(a)-d(A_a)$. For instance, with $A(w)=U$ and $|w|=n$,
\[
 F_{n+1}(UA_a)=F_n(U)A_a+UT(a),
 \qquad G(UA_a)=U\big(T(a)-d(A_a)\big).
\]
Set $U=I$ and repeat with a letter on the left. Since products $UA_a$ and products $A_a U$ each span all matrices, $G$ commutes with all left and right multiplications. For example, writing $V=\sum_i U_i A_{a_i}$ gives $G(UV)=UG(V)$. Thus $G(I)$ is central and $G=\lambda\,\id$. Using $T(a)=l(a)+r(a)+A_a C=[Y,A_a]+\lambda A_a$ in \eqref{eq:N3} gives
\[
 B(a,c)=(Y A_a-l(a))A_c-A_a(Y A_c-l(c))+\lambda A_a A_c.
\]
With $X(a)=Y A_a-l(a)$ it remains to show $\lambda=0$.

\midtitle{Removing the scalar term}
On a ring of length $N=2\ell\ge4$ set $Q=\Tr_W(\cl_1\cdots\cl_N)$. Testing against $zz$ yields $\dim W$, so $Q\ne0$. In the full product the contribution $X(a)A_c$ from a bond cancels $-A_b X(a)$ from the bond on its left. Cyclicity of the auxiliary trace gives the same cancellation across the seam. Hence
\[
        2\kk Q=N\lambda Q,\qquad
        N\lambda\|Q\|_2^2=2\tau(Q\{H,Q\})=0 .
\]
Here $Q$ is Hermitian since its coefficients are real. This proves $\lambda=0$ and thus \eqref{eq:N2}.

\subsection{From two-letter cancellation to a three-site identity}
We now restrict to $b=0$, as needed for the isotropic chain. For the two-body interaction $v$ define
\[
 \rho=\{v_{12},v_{23}\},\qquad
 U=-\pi\{v_{12},\rho\},\quad V=-\pi\{v_{23},\rho\},\quad \Rr=U+V .
\]
Here $\pi$ projects both end sites onto their traceless parts. Reading the middle of a three-site tensor against $a$ leaves a coefficient matrix on the ends. For example $\tr(a\{S_i,S_j\})=-(L_a)_{ij}$ gives $\rho_a=-J L_a J$. The right index of $U_a$ and the left index of $V_a$ lie in $W$. Extend matrices on $W$ by zero outside it.

\midtitle{Two ways to read four sites}
\[
             \boxed{\,J B(a,c)=V_a L_c J+J L_a U_c\,}. \tag{N4}\label{eq:N4}
\]
Indeed, set $u=v_{12}$, $v'=v_{23}$, $w=v_{34}$ and $D_*=\{\{u,v'\},w\}=\{u,\{v',w\}\}$. Reading the two middle sites against $a,c$ gives $J L_a J L_c J$ for $D_*$. Expand one copy of $\{v',D_*\}$ using each bracketing,
\[
 2\{v',D_*\}=\{\{v',\{u,v'\}\},w\}+\{u,\{v',\{v',w\}\}\}.
\]
The cross terms $\{\{u,v'\},\{v',w\}\}$ cancel with opposite signs. Reading the same two letters now gives \eqref{eq:N4}. On the left $J P_W=J$, so the two-letter coefficient $J L_a J L_c J$ equals $J A_a A_c$. Acting with $2v'$ on these letters gives $JB(a,c)$. In the first term on the right the three-site part yields $-V_a$, and extension by the next bond yields $-L_c J$. The other end works identically. An identity discarded by $\pi$ vanishes inside the commutator at the inner end or in the final projection at the outer end. We retain identity components in the middle.

\midtitle{An endpoint condition}
Substituting \eqref{eq:N2} in \eqref{eq:N4} gives
\[
           (V_a-JX(a))\,L_c J=-J L_a\,(U_c+JX(c)).
\]
Concatenating $L_cJ$ horizontally over a basis of letters gives a surjection. Stacking $J L_a$ vertically gives an injection. Indeed the orthogonal complement of the former image and the kernel of the latter are both the commutant of $W$ in $\bg$. Thus a single matrix $P$ gives
\[
 V_a-JX(a)=J L_a P,\qquad U_a+JX(a)=-P L_a J
\]
To check this, call the vertical stack $D_1$ and the horizontal concatenation $D_2$, and write the previous identity as $K_1D_2=-D_1 K_2$. With a left inverse $D_1^-$, put $P=D_1^- K_1$. Then $K_2=-P D_2$ and substitution gives $(K_1-D_1P)D_2=0$, hence $K_1=D_1 P$. Adding yields
\[
             \boxed{\ \Rr_a=J L_a P-P L_a J\quad(\text{for all }a).\ } \tag{E}
\]
Reflection changes the sign of $\Rr_a$, and $L_a$ is skew-symmetric. Transposing the right side replaces $P$ by $P^{\mathsf T}$. We can therefore retain only $(P-P^{\mathsf T})/2$.

\note{Conversely, under (E) both indices of $V_a-JL_aP=-U_a-P L_aJ$ lie in $W$. Since $J|_W$ is invertible this matrix can be written as $JX(a)$, recovering \eqref{eq:N2}. We never need to invert $J$ on the whole space.}

\subsection{Closing the argument for arbitrary isotropic spin}
For isotropic chains average $P$ in (E) over rotations. The complex single-site matrix space is the tensor product of spin $S$ with its dual. Angular momentum addition gives
\[
             \bg_{\mathbb C}=V_1\oplus V_2\oplus\cdots\oplus V_{2S}
\]
with multiplicity one. An invariant $P$ is therefore scalar on each component. Being real skew-symmetric, its average vanishes. The left side of (E) is rotation covariant, so $\Rr=0$. Vanishing of the component supported at both ends makes the original three-site expression a sum of two adjacent terms. After rotation averaging, one-body terms are scalar and two-body terms are exchange even. Odd reflection parity thus gives $Y_{23}-Y_{12}$, precisely \eqref{eq:R}.

\midtitle{Verifying the two assumptions}
The matrix $J$ also acts by a scalar $c_j$ on each $V_j$, so $W$ is the sum of the components with $c_j\ne0$. Each $V_j$ has a real Hermitian form. For $j>0$ the span of $\{V_j,V_j\}$ contains $V_1$. Indeed use $\tr(\{s,x\}y)=\tr(s\{x,y\})$ and the nontrivial action of $s\in V_1$ on $V_j$. The span is rotation invariant, so a nonzero projection onto $V_1$ implies inclusion of $V_1$. Commuting with all of $V_j$ therefore implies commuting with all three spin components, hence being scalar.

\midtitle{Generating all matrices through the largest spin component}
Let $m=\max\{j:c_j\ne0\}$. For $s\in V_1$ the matrix $A_s$ on $V_j\subset W$ is $c_j$ times a spin generator. Complexifying and using raising and lowering operators, $A_{S^+}^{2m}$ is a rank-one map from lowest to highest weight in $V_m$ and vanishes elsewhere. Multiplying on both sides by zero to $2m$ copies of $A_{S^-}$ gives all matrix units on $V_m$. To equalize the lengths at $6m$, use that $A_{S^+}$ is a nonzero multiple of $[A_{S^z},A_{S^+}]$ on $V_m$. Specifically, with $p,q$ lowerings on the two sides, replace one raising factor by $\ad_{A_{S^z}}^{\,4m-p-q}A_{S^+}$. On $V_m$ this is a nonzero multiple of the original factor. Every expanded term has length $6m$, and $2m$ raisings still annihilate the smaller components.

Finally append an arbitrary letter on either side. The span of $L_a V_m$ over $a$ is all of $\bg$ because its orthogonal complement is the commutant just computed. Thus the resulting columns and rows each span all directions in $W$. This proves (I) at length $6m+2$. Full spanning after complexification of real matrices implies full spanning over the reals.

Both assumptions now hold. If \eqref{eq:R} fails, at least one of the three lengths in Lemma B.2 admits $w$ with $A(w)=0$ and $Z(w)\ne0$. This $w$ is independent of $O$. Only the endpoint functionals need to be chosen for $O$. Applying the detection principle proves Lemma B.1.\hfill\qedsymbol

%% file: pauli.tex
\clearpage
\section{A uniform lower bound at fixed field}\label{app:pauli}
We prove that in Theorem B(iv), even a choice of axis at each order cannot avoid maximal growth. To suit the Pauli normalization, in this appendix write
\[
  \{A,B\}=[A,B]/(2\ii),\qquad
  \kk O=\{H,O\},\qquad U_p(O)=\{O_R,\kk^p O_0\}
\]
Absorbing the factors per bracket in Lemma 2, it suffices to choose $R,p=O(m)$ depending on direction and show
\[
      \|U_p(O)\|_2\le C^m,\qquad \|\kk^m U_p(O)\|_2\ge c_*^m m!\tag{P1}\label{eq:P1}
\]
with direction-independent constants. Here $O$ is the spin along the unit vector $\bm u$.

\bars{At rank three the same three-letter test works in every direction. At ranks two and one the endpoint factors can vanish on certain axes. There we change the step count and then combine the two estimates to obtain uniformity.}

\subsection{Detecting nonintegrability with three letters}
For invertible $J=\operatorname{diag}(a,b,c)$ in the nonintegrable case, cyclically permute axes so that $h_z(a-b)\ne0$. Otherwise the field vanishes or $J$ is rotationally symmetric around the field axis.

\midtitle{Shortest propagation}
Set $p=R$. For $\kk^R O_0$ to reach $R$, every step must extend to the right. When reading the Pauli letter $i$ from the left, update the leading row vector with
\[
 (A_i)_{uv}=\epsilon_{vui}J_v,\qquad
 A_x=\begin{pmatrix}0&0&0\\0&0&-c\\0&b&0\end{pmatrix}
\]
where $\epsilon$ is the alternating symbol and $(J_x,J_y,J_z)=(a,b,c)$. This describes the action of $J_v\sigma^v\sigma^v$ on a leading $\sigma^u$. All interior letters are therefore traceless. For a word $P$ of length $R$ the corresponding coefficient vector at the endpoint of $U_R$ is $\bm u\times(\bm u^{\mathsf T} A(P))^{\mathsf T}$ where $A(P)$ is the ordered product. Shortest propagation gives $\|U_R\|_2\le C^R$.

\midtitle{Repeating a three-letter word created in one step}
Write the field action as $Bv=\bm h\times v$ and $\dot A_i=\sum_j B_{ij}A_j$. Multiplication gives
\[
 A_xA_yA_x=0,\qquad
 \dot A_x A_y A_x+A_x\dot A_y A_x+A_x A_y\dot A_x
            =h_z c(a-b)A_x .
\]
Indeed $\dot A_x=-h_z A_y+h_y A_z$ and $\dot A_y=h_z A_x-h_x A_z$. The $h_x$ term vanishes by $A_x A_z A_x=0$ and the $h_y$ terms by $A_zA_yA_x+A_xA_yA_z=0$. The rest follows from $A_x^2=-bc\,\operatorname{diag}(0,1,1)$ and cyclic permutations.

For the six letters $W=X\,(XYX)\,XX$, the sum of coefficient matrices with a single field action inside the parentheses is thus $\lambda\Pi$, where $\lambda=h_z c(a-b)(bc)^2\ne0$ and $\Pi=\operatorname{diag}(0,1,1)$.

Take $R=2+6m$. In $\kk^m U_R$ require two initial letters $P$ followed by $m$ copies of $W$. An untouched parenthesis gives a zero product. No bond can touch two parentheses. The actions consequently have disjoint supports, and any bond action either leaves an identity letter or vanishes. Only the $m!$ orderings of the field actions survive. The endpoint coefficient is
\[
 m!\lambda^m\,\bm u\times(\bm u^{\mathsf T}A(P)\Pi)^{\mathsf T}.
\]
Choose $j$ with $|u_j|\ge1/\sqrt3$ and $i\in\{y,z\}$ distinct from $j$. Put $P=\sigma^i\sigma^j$. Then $A_iA_j$ is a nonzero multiple of $E_{ji}$ and $|\bm u\times e_i|\ge |u_j|$, proving \eqref{eq:P1} uniformly.

\subsection{Maintaining the bound near exceptional directions}
Set $R=6m+1$. Let $d$ be the Euclidean distance from the axis to the finite exceptional set below, or one for an empty set. At the usual step count $p$ we prove
\[
 \|\kk^m U_p(O)\|_2\ \ge\ c_0^m m!\,d^2. \tag{P2}\label{eq:P2}
\]
At an exceptional axis $O_*$ we verify \eqref{eq:P1} at a different count $p'$.

\midtitle{Rank two}
As in the proof of Theorem A.5 of Shiraishi and Tasaki~\cite{stgrowth}, we obtain a factorial by counting the orders in which the field can change the letters inside a Pauli string. Here we make these changes at well-separated sites and use the amplification argument of Lemma 2 to obtain the lower bound for maximal growth.

Write the interaction in its diagonal plane as $aXX+bYY$, $ab\ne0$. The in-plane field is nonzero. For both ranks write the axis as $(u,v,w)$. The first step places the leading spin in the plane. Each subsequent extension must use the other of $X,Y$. Thus at $p=R$ an in-plane leading spin leaves $Z$ behind and its column vector is updated by $S=\left(\begin{smallmatrix}0&a\\-b&0\end{smallmatrix}\right)$. Reading $Z$ on the first step and taking the $Z$ component of the last commutator gives, up to sign, $(-ab)^{3m}(bu^2+av^2)$. Reading $Y$ first and $Y$ last gives $(-ab)^{3m}aw^2$ up to sign.

Here we used $S^2=-abI$. Only $aXX$ acting on $Z$ leaves $Y$ on the first step, and the last $Y$ requires another factor $w$.

Use the field to turn the $Z$ letters at $3,9,\ldots,6m-3$ into in-plane letters. Every specified position must be touched and the bonds commute with $ZZ$, so only the $m!$ field orderings survive. For example, require $Y$ if the field has a nonzero $X$ component. Hold the field direction fixed along with the couplings.

The two coefficients vanish simultaneously exactly when
\[
 w=0,\qquad bu^2+av^2=0,\qquad u^2+v^2=1
\]
For $ab>0$ there are no exceptional axes and compactness gives uniformity. For $ab<0$ there are four exceptional points. Near them write $(u,v)=\sqrt{1-w^2}(\cos t,\sin t)$. All zeros $t_*$ of $b\cos^2 t+a\sin^2 t$ are simple, so
\[
 w^2+|bu^2+av^2|\gtrsim w^2+|t-t_*|\gtrsim d^2.
\]
Away from those neighborhoods the left side is bounded below by a positive constant. This gives \eqref{eq:P2}.

\midtitle{An extra step at an exceptional rank-two axis}
Let $P$ be exceptional and take $Q$ in the plane so that $P,Q,Z$ form a right-handed orthonormal frame. The $QQ$ coefficient is $bu^2+av^2=0$. Thus the interaction is $a'PP+b'(PQ+QP)$ with $b'\ne0$, and the field is $fP+gQ+lZ$. For $p'=R+1$ the component with left endpoint $-1$ is
\[
                  (b')^{R+1}P_{-1}Q_0 Z_1\cdots Z_R .
\]
If the left extension comes after a right extension, the right tip stays $P$ and the final commutator kills it. Going left first gives $-b'P_{-1}Z_0$. Extending with $P_0Q_1$ next gives $(b')^2 P_{-1}Q_0Q_1$. Thereafter $Q\mapsto b' Z\otimes Q$ is the only term keeping $Q$ at the tip. A tip that changes to $P$ cannot return to $Q$, so this path is unique.

To use this component we must preclude spending one of the remaining $m$ steps on creating the left endpoint. At the specified interior positions require $P$ if $g\ne0$ and $Q$ if $g=0$. We show that $U_{p'}$ itself contains no such letter at any specified position.

Besides the $R$ first arrivals to the right, the one extra step has only four possibilities.
\begin{enumerate}[label=(\roman*)]
\item An initial left extension leaves only $Z$ in the interior as just shown.
\item An action behind the leading edge, including a later left extension, or a bond within the visited interval, leaves the tip at $P$ or makes it retreat. Ordinary extension gives $P\mapsto -b' Z\otimes P$. On the last pair $ZP$, the terms $PP$ and $QP$ leave a final identity, while $PQ$ commutes. A retreat leaves too few steps.
\item A field at the tip turns $P$ into $lQ-gZ$. A surviving non-$Z$ interior letter can arise only from $-gZ$ followed by emission of $Q$. The action of $P\otimes Q$ then leaves $Q$. Emitting $P$ gives zero at the final commutator. The $lQ$ term can leave only $Z$.
\item Overshooting to $R+1$ uses only ordinary right extensions, leaving the interior unchanged at $Z$.
\end{enumerate}

Thus all $m$ steps are forced in the interior. Also requiring the left endpoint $-1$ selects just the displayed term. Turning $Z$ into $P$ or $Q$ has coefficient $g$ or $-f$, respectively, and $f\ne0$ if $g=0$. The bonds commute with $ZZ$ on either side of each specified position. The coefficient therefore has modulus $m!|b'|^{R+1}$ times the $m$th power of the modulus of this nonzero field coefficient.

\midtitle{Rank one}
Take $JZZ+fX+gZ$ with $Jfg\ne0$. For $p=2R-1$, after every extension by $ZZ$ the new tip $Z$ must be rotated to $-Y$ by the $X$ field before the next extension. The interior consists of $X$ letters. This is shortest because every first arrival gives $Z$ and only $fX$ can first create a letter there that fails to commute with $Z$. The left bond can turn $Z$ into the identity but cannot produce a transverse component. The endpoint factors are cross products of the axis with $Z$, so $\|U_p\|_2=|J|^R |f|^{R-1}(u^2+v^2)$ with exceptional axes $\pm Z$. Here $u^2+v^2=(1+|w|)d^2/2\ge d^2/2$. At those axes take $p'=2R+1$ and also use $fX$ at the beginning and end to rotate $Z$ into the transverse plane. Omitting either kills the extension or the final commutator, so the order is unique and $\|U_{p'}\|_2=|J|^R |f|^{R+1}$. In both cases $ZZ$ commutes with $XX$. Changing the $m$ specified letters to $Y$ multiplies the corresponding norm by $m!|g|^m$.

\midtitle{Combining the estimates}
Even at $p'$ there are at most two extra operations beyond the shortest sequence. The required extensions and, at rank one, the rotations of successive tips have a fixed order. Select the first arrival at each site and, at rank one, the first $fX$ there before the next first arrival. The times and locations of the at most two extra steps admit $O((m+1)^4)$ choices, with a bounded number of letters per step. Thus $\|U_{p'}\|_2\le C^m$ even with different unit spins at the two ends. By bilinearity and support width $O(m)$, comparison with a nearest exceptional direction gives
\[
 \|\kk^m(U_{p'}(O)-U_{p'}(O_*))\|_2\le d(C_2 m)^m .
\]
Indeed, replacing the endpoints one at a time introduces a factor $d$, and each subsequent commutator multiplies the norm by at most $C_3m$ on an interval of length $O(m)$. Write the exceptional lower bound as $c_1^m m!$ and fix
\[
 B>\max\{0,\log(2e C_2/c_1)\}
\]
Since $m!\ge(m/e)^m$, for $d\le e^{-Bm}$ the error is at most half the lower bound. For $d>e^{-Bm}$, \eqref{eq:P2} gives the lower bound $(c_0 e^{-2B})^m m!$. Both give \eqref{eq:P1} uniformly in the axis.

\note{Constants are chosen for each fixed model. No uniformity is implied as couplings approach integrable points.}

%% file: xxz.tex
\clearpage
\section{Longitudinal growth in axially symmetric chains}\label{app:xxz}
\subsection{Two equal couplings}
When two zero-field couplings have the same modulus, an odd-site $\pi$ rotation if necessary and a permutation of axes make them equal. This reduces the axially symmetric cases under consideration to
\[
 H=H_0+h\sum_jZ_j,\qquad H_0=\sum_j\big[J(X_jX_{j+1}+Y_jY_{j+1})+
                      \Delta Z_jZ_{j+1}\big],\quad J\Delta\ne0
\]
Working on sufficiently long open chains avoids any parity issue with periodic boundaries. Let $n_j=(1+Z_j)/2$ and interpret $\LL,\RR$ of Lemma 3 as physical particle configurations. Let $T$ be the sum of nearest-neighbor right hops, $S=T^\dagger$ and $V=\sum_j n_j n_{j+1}$. On finite-particle configurations on the line, subtracting the vacuum energy gives
\[
 H_0=2J(T+S)+4\Delta V-4\Delta\sum_jn_j .
\]
On finite open chains additional endpoint corrections lie outside the interval used at each order and do not affect local commutators. The number term commutes with $n_0$ and cannot contribute to the shortest transverse process below.

\midtitle{A square for transverse components}
Put $\LL'=\LL\setminus\{0\}$ and $S^+_0=(X_0+\ii Y_0)/2$. Creation at the origin preserves the position sum. Since $\LL'$ and $\RR$ differ in that sum by $m^2$, only right hops can contribute at order $m^2$. Lemma 3 gives
\[
 \boxed{\ \mt{\RR}{\ad_{H_0}^{m^2}(S^+_0)}{\LL'}=
              (2J)^{m^2}2^{m-1} f_m\ }. \tag{X1}\label{eq:X1}
\]

\midtitle{Longitudinal field and measurement direction}
The field commutes with $H_0$. In a common eigenbasis the spectral measure of $\ad_{H_0}$ assigns squared matrix elements of $O$ divided by the Hilbert space dimension to energy differences. Adding the field preserves these weights. A single-site observable changes $\sum Z_j$ only by $0,\pm2$, so the $L^{2n}$ norm of the frequencies changes by at most $2|h|$. Components with different particle-number changes are orthogonal, hence \eqref{eq:X1} suffices for any fixed nonzero transverse component. We treat the remaining longitudinal direction below.

\note{All unspecified sites in matrix elements are vacant. Formal calculations on the line agree at each order with those on chains with sufficiently distant boundaries. Since the support width at order $p$ is at most $2p+1$, passing from an entry to a norm lower bound costs at most a factor $2^{p+1/2}$.}

\subsection{The first possible order in the longitudinal direction}
Let $p=m^2+m-1$. We will prove
\[
 \boxed{\mt{\RR}{\ad_{H_0}^p(n_0)}{\LL}=(2J)^{m^2}(-4\Delta)^{m-1}
                               \frac{p!}{(m^2)!} f_m .} \tag{X2}\label{eq:X2}
\]
The position sums of $\LL$ and $\RR$ require at least $m^2$ right hops. Since the configurations share no particle positions, this entry also requires at least $m$ creators and $m$ annihilators.

Let $\bo k$ be the space of number-preserving operators of body order at most $k$, counting creators in normal-ordered Jordan--Wigner fermion monomials. Then $[\bo i,\bo j]\subseteq\bo{i+j-1}$. Indeed, in a product of two such monomials the term without contractions has the same sign in either ordering and cancels in the commutator. Every surviving term contracts at least one pair. Since $T,S$ are one-body and $V$ is two-body, reaching body order $m$ from $n_0$ needs at least $m-1$ uses of $V$. At order $p$ it therefore suffices to extract $g^{m-1}$ for the auxiliary operator $T+gV$.

\midtitle{A step with an occupied neighbor}
Let $\sh$ be the one-particle left shift and $D=I-g\sh$. For $x_1<\cdots<x_m$ on the line set
\[
 W\ket{x_1,\ldots,x_m}=\ket{x_1}\wedge D\ket{x_2}\wedge\cdots\wedge D^{m-1}\ket{x_m}.
\]
Since $W=I+O(g)$ it has a formal inverse. Each coefficient of $g^k$ decreases the position sum by $k$, also in the geometric expansion of the inverse. We claim $TW=W(T+gV)$. If the right neighbor is vacant the right shift commutes with $D$. If occupied, before applying the common $D^{i-1}$ to both factors we have
\[
 \ket{x+1}\wedge D\ket{x+1}=g\ket{x}\wedge D\ket{x+1}
\]
which gives the interaction for that adjacent pair. Consequently
\[
 e^{t(T+gV)}=W^{-1}e^{tT}W.
\]
We have reduced the evolution to free hopping. The price is that we must control how many particles participate in the transformed $n_0$.

\midtitle{Transforming the observable}
Write the density at the origin as a difference of half-line populations $n_0=N_0-N_{-1}$. For $a=0,-1$ put $N=N_a=\sum_{j\le a}n_j$, $F=W N W^{-1}$ and $G=-\log\Gamma(D)=gS+O(g^2)$. Each coefficient of $G$ is one-body because it sums the actions of $-\log D$ on the individual particles. On a configuration with $N=r$, factor $i$ of $e^{rG}W$ is $D^{i-1-r}\ket{x_i}$. For $i\le r$ it moves only left. For $i>r$, $x_i\ge a+i-r$ and even the largest left move $i-1-r$ cannot cross the cut.

Hence $e^{rG}W$ maps the $N=r$ subspace into itself and has constant term the identity, so it is invertible there. Thus $e^{rG}Fe^{-rG}$ acts as $r$ on this subspace. Summing over eigenspaces gives
\[
                       \sum_{j\ge0}\frac{(\ad_G)^j F}{j!}N^j=N . \tag{X3}\label{eq:X3}
\]
\note{The variables $t,g$ are formal. Only finitely many moves enter any coefficient. For the related one-directional exclusion process motivating $W$, see Ref.~\cite{schutz}.}

\subsection{Reducing cancellations to a binomial identity}
\midtitle{The component of highest body order}
Equation \eqref{eq:X3} inductively gives $F_k=[g^k]F\in\bo{k+1}$. More precisely,
\[
 F_k\equiv\frac{(-1)^k}{(k+1)!}(\ad_S)^k N^{k+1}
                              \pmod{\bo k}.
\]
Indeed $\ad_G$ does not increase body order, while multiplication by $N^j$ adds at most $j$. In a term with $j\ge1$ suppose the $G$ factors accompanying $F_{k-i}$ have total degree $i$. Then $i\ge j$. Induction bounds the body order by $k-i+1+j$. Only $i=j$ can reach $k+1$. At highest body order we may therefore replace $G$ by $gS$ in \eqref{eq:X3}. For $k\ge1$ this gives the recurrence
\[
 F_k\equiv-\sum_{j=1}^k\frac{1}{j!}(\ad_S)^j(F_{k-j})N^j
                  \pmod{\bo k}.
\]
Substituting the proposed expression and writing $N(x)=e^{xS}Ne^{-xS}$ reduces the claim, up to a constant, to the vanishing of
\[
         [x^k]\sum_{j=0}^{k+1}(-1)^j\binom{k+1}j N(x)^{k+1-j} N^j .
\]
Interchanging two one-body factors gives a difference of body order at most $k$ in this product. Thus modulo $\bo k$ the sum is $(N(x)-N)^{k+1}$, whose indicated coefficient vanishes. The base case is $F_0=N$.

\midtitle{Using the boundary commutator again}
We have $W\ket{\LL}=\ket{\LL}$, and $\bra{\RR}W^{-1}$ is a linear combination of bras with all particles at positive positions. Indeed, in $\LL$ all targets within $i-1$ steps to the left of particle $i$ are blocked by earlier particles. Both $W$ and its formal inverse move kets only to the left and hence bras only to the right. Free conjugation preserves body order. Thus at degree $g^{m-1}$ only the highest body order in $F_{m-1}$ contributes. Spending any power of $g$ on $W^{-1}$ on the bra side leaves an $F_k$ of body order at most $m-1$, unable to connect the two disjoint configurations. We may replace $N^m$ by the falling factorial $N(N-1)\cdots(N-m+1)=m!\,\Pi_a$ on the $m$-particle sector, where $\Pi_a$ projects onto configurations with all particles at or below $a$. We obtain
\[
 [g^{m-1}]\mt{\RR}{e^{t(T+gV)} N e^{-t(T+gV)}}{\LL}
   =(-1)^{m-1}\mt{\RR}{e^{tT}(\ad_S)^{m-1}(\Pi_a)e^{-tT}}{\LL} .
\]

Restrict $T,S$ to the half-line of positions at most zero, writing $T_0,S_0$. Then $[T_0,S_0]=n_0$ and $T_0\ket{\LL}=0$. Creating a hole at zero from $\ket{\LL}$ requires $m$ left moves. Hence for $k<m$, $T_0 S_0^k\ket{\LL}=k S_0^{k-1}\ket{\LL}$, interpreted as zero for $k=0$. Right moves cannot return across the wall once they cross it, so
\[
             \Pi_0 e^{-tT} S^k\ket{\LL}=e^{-tT_0}S_0^k\ket{\LL}=(S-t)^k\ket{\LL} .
\]
On the full line $[T,S]=0$. Expand the commutator and move $S^k$ to the right of $e^{-tT}$ in each term to get
\[
 (\ad_S)^{m-1}(\Pi_0)e^{-tT}\ket{\LL}
 =\sum_{k=0}^{m-1}(-1)^k\binom{m-1}k S^{m-1-k}(S-t)^k\ket{\LL}
 =t^{m-1}\ket{\LL}.
\]
For $\Pi_{-1}$ all terms vanish. Fewer than $m$ left moves cannot put all particles at negative positions, and subsequent right moves cannot help. Taking $n_0=N_0-N_{-1}$ and using $\mt{\RR}{e^{tT}}{\LL}=f_m t^{m^2}/(m^2)!$, multiply the $t^p$ coefficient by $p!$ and the couplings to obtain \eqref{eq:X2}.

\note{Dividing the absolute entry by $2^{p+1/2}$ gives a normalized Hilbert--Schmidt lower bound. Taking the $p$th root loses only a constant, and the argument following Lemma 3 passes to every order. Longitudinal and transverse components cannot interfere because they change particle number differently. The bound is not uniform in a joint limit of increasing order and $\Delta\to0$.}

%% file: xyz.tex
\clearpage
\section{Square-root lower bound for fully anisotropic XYZ}\label{app:xyz}
We prove $M_n\gtrsim\sqrt n$ along each axis in zero-field XYZ when the three couplings are nonzero and have distinct moduli. Unlike Appendix~\ref{app:xxz}, no choice of axis conserves the number of up spins. We describe two product states by paths whose upward edges represent particles and downward edges vacancies. Start on the left of the figure and insert a single operator at the origin. For a nonzero matrix element the two paths must end up in the same vertical order everywhere away from the origin.
\begin{center}
\begin{tikzpicture}[x=.70cm,y=.43cm,font=\small]
\foreach \a/\lab in {0/Initial paths,11/A first contributing pair}{
\begin{scope}[xshift=\a*0.70cm]
\draw[soft,line width=.45pt,step=1] (0,-2) grid (8,4);
\draw[stone,dashed] (4,-2.45)--(4,4.4);
\foreach \x/\v in {0/$-4$,4/$0$,8/$4$}{\node[below,color=stone] at (\x,-2.2) {\v};}
\node[color=navy,font=\small\sffamily\bfseries] at (4,5.45) {\lab};
\end{scope}}
\draw[teal,very thick,mark=*,mark size=1.65pt] plot coordinates {(0,0)(1,1)(2,2)(3,3)(4,4)(5,3)(6,2)(7,1)(8,0)};
\draw[redink,very thick,dashed,mark=square*,mark size=1.65pt] plot coordinates {(0,2)(1,1)(2,0)(3,-1)(4,-2)(5,-1)(6,0)(7,1)(8,2)};
\draw[teal,very thick,mark=*,mark size=1.65pt] plot coordinates {(11,0)(12,1)(13,0)(14,-1)(15,0)(16,-1)(17,0)(18,-1)(19,0)};
\draw[redink,very thick,dashed,mark=square*,mark size=1.65pt] plot coordinates {(11,2)(12,3)(13,2)(14,1)(15,0)(16,1)(17,2)(18,1)(19,2)};
\draw[navy,thick] (15,0) circle[radius=6pt];
\node[teal] at (9.5,3.5) {$A$};
\node[redink] at (9.5,-1.5) {$B$};
\end{tikzpicture}\\[-2pt]
{\small\color{stone}$m=4$. Sites run horizontally. Solid and dashed paths denote $A$ and $B$. After 15 steps only the circled origin has equal heights.}
\end{center}

After summing all interference terms, a factor $f_m$ remains at commutator order $N=m^2-1$. Insertion at the origin supplies the last step. We first choose product states so that only corners move. Then at the first possible order all histories have common complex weights up to a single variable at the origin. Finally we sum the signed counts into a binomial and bound the remaining finite difference from below.

\bars{Our goal is $\|\ad_H^N O\|_{2,\tau}\ge e^{-C m^2} f_m$. Taking the $N$th root gives $M_N\gtrsim m$. The $L^{2n}$ norm of frequency under the spectral probability measure is nondecreasing. Since consecutive values of $N$ have ratio tending to one, $M_n\gtrsim\sqrt n$ follows at every large order.}
\note{The same reasoning works at $N=m^2$ and $N=m^2+m-1$. An $O(m)$ difference between $N$ and $m^2$ does not change the order after taking the $N$th root.}

\subsection{Choosing spin directions on a circle}
Permute axes and rotate odd sites by $\pi$ if needed to arrange $a>b>|c|>0$. An odd-site rotation changes two coupling signs together. Use an even ring and keep site zero fixed.

\midtitle{A rule for one step}
For an angle $t$ define $s=\circmap t$ by
\[
 \Phi(t,s)=b\cos t\cos s+a\sin t\sin s=c,\qquad \partial_s\Phi<0.
\]
The amplitude exceeds $|c|$, so there are two solutions and the derivative sign selects one. Put
\[
 q(t)=\sqrt{b^2\cos^2t+a^2\sin^2t-c^2}>0 .
\]
On this branch $\partial_s\Phi=-q(t)$ and $\partial_t\Phi=q(s)$. The latter derivative has modulus $q(s)$ and is positive at $t=0$, hence everywhere by continuity. By symmetry the other branch is $\circmap^{-1}$. It follows that
\[
 \frac{d s}{d t}=\frac{q(s)}{q(t)},\qquad
 d\nu(t)=\frac{dt/q(t)}{\int_0^{2\pi} du/q(u)}
 \quad\text{ is }\circmap\text{-invariant.} \tag{E1}\label{eq:E1}
\]
A return after two steps would contradict distinctness of the branches. Two steps cannot reach the antipode either, since $\Phi(t+\pi,s)=-c\ne c$.

\midtitle{The action on one bond}
Choose $t_*$ freely and write $t_r=\circmap^r t_*$, $z_r=e^{\ii t_r}$, $v_r=v(z_r)=(1,z_r)^{\mathsf T}$ and $F_r=2\ii z_r q(t_r)$. For $h=aXX+bYY+cZZ$ and $e=(0,1)^{\mathsf T}$ we have
\[
 h(v_r\otimes v_{r\pm1})
 =d\,v_r\otimes v_{r\pm1}
 \ \pm F_r e\otimes v_{r\pm1}\ \mp F_{r\pm1}v_r\otimes e . \tag{E2}\label{eq:E2}
\]
Indeed with $z=z_r$, $w=z_{r\pm1}$, $p=a-b$ and $l=a+b$, we get $d=c+pzw$. The second coefficient is $(l-pz^2)w-2cz=-2\ii z\,\partial_s\Phi(t_r,t_{r\pm1})=\pm F_r$. The remaining entry agrees if
\[
 p(1+z^2w^2)-l(z^2+w^2)+4czw=0,
\]
which is precisely $\Phi(t_r,t_{r\pm1})=c$. This verifies the local identity.

\note{The chiral product states and their local cancellation were inspired by Zhang, Klümper, and Popkov~\cite{openxyz,periodic}. We assume no elliptic parametrization, completeness of eigenstates, or periodicity of angle orbits.}

\subsection{Determining the first possible order}
On an even ring of length $L=4m^2$ take integer heights $A_j$ with neighboring increments $\pm1$, and similarly for $B_j$. Set
\[
 \ket{A}=\bigotimes_j v_{A_j},\qquad
 \langle B^\flat|=\bigotimes_j\left(v_{B_j}^{\mathsf T}
 \begin{pmatrix}0&-1\\1&0\end{pmatrix}\right).
\]
The bra uses the bilinear row $(z_{B_j},-1)$ at each site without complex conjugation. We have $h^{\mathsf T}=h$ and $[h,J_0\otimes J_0]=0$ with $J_0$ the displayed $2\times2$ matrix. Right action on a bra thus uses the same coefficients as left action on a ket.

\midtitle{Moving only peaks and valleys}
Sum \eqref{eq:E2} around the ring. At a straight segment the two coefficients of $e$ cancel. A peak at height $r$ leaves $-2F_r e$ and a valley leaves $2F_r e$. Write $D_r=z_{r+2}-z_r$. Apart from terms preserving the path, we get
\[
 \text{peak}\quad r\longmapsto r-2,\quad w_-(r)=\frac{2F_r}{D_{r-2}},
 \qquad
 \text{valley}\quad r\longmapsto r+2,\quad w_+(r)=\frac{2F_r}{D_r}. \tag{E3}\label{eq:E3}
\]
by $v_{r+2}-v_r=D_re$. By the two-step property and compactness of the circle, $D_r$ is uniformly bounded away from zero. So are $F_r$ and $w_\pm(r)$.

For instance, a peak $(r-1,r,r-1)$ becomes $(r-1,r-2,r-1)$. This exchanges slopes $(+1,-1)$ with $(-1,+1)$ while preserving all other heights.

\midtitle{A necessary condition for a nonzero matrix element}
For $m\ge2$ use the distance $|j|$ from zero on the ring to specify the initial paths,
\[
 \begin{array}{c|cc}
  & A_j & B_j \\ \hline
 |j|\le m & m-|j| & 2-m+|j|\\
 |j|>m & (|j|-m)\bmod 2 & A_j+2
 \end{array}
\]
Expand $\langle B^\flat|\ad_H^n(O)|A\rangle$. Each step acts positively on $B$ or negatively on $A$. Throughout, $\del_j=(A_j-B_j)/2$ is integral. It changes by at most one between neighbors, and one step can change at most one value by $\pm1$.

If the final $\del_j=0$ at $j\ne0$, the local factor $z_{B_j}-z_{A_j}$ vanishes. Removing zero leaves a connected path, so all remaining differences must have the same sign for a nonzero term. The $L-2m-1$ exterior sites start at $-1$, requiring at least $2(L-2m-1)$ steps just to make them positive. For $n\le m^2-1$ this is impossible. Thus $\del_j\le-1$ away from zero and $\del_0\le0$ are necessary.

\note{We need no linear independence of product states. Periodic angle orbits could give additional zeros at distinct heights. We have used only a necessary condition.}

\subsection{Reducing all path weights to one variable at the origin}
Summing the required decreases at each site gives
\[
 n\ \ge\ \sum_{|j|<m}(m-|j|)-1=m^2-1=:N .
\]
At $n=N$ every step lowers a peak of $A$ or raises a valley of $B$. No diagonal term or exterior move is allowed. The final differences are $\del_0=0$ and $\del_j=-1$ elsewhere. Indeed, for $0<|j|<m$ there are exactly $m-|j|$ decreases, and at zero exactly $m-1$. Thus at the end the origin is a peak of $A$ and a valley of $B$, with the neighboring heights fixed by the common height.

\midtitle{Eliminating choices away from zero}
At site $j$ let $s=A_j$, $r=B_j$ be the initial heights. For $j\ne0$ the final $A_j$ is two below $B_j$. If $A$ is lowered $k$ times and $B$ raised for the remaining moves, multiply the weights $w_\pm$ by the final local factor $D_{s-2k}$. For now omit the commutator signs.

Lowering $A$ once more and undoing the last raise of $B$ preserves this product because, with $u=s-2k$,
\[
          w_-(u)D_{u-2}=2F_u=w_+(u)D_u
\]
We may therefore evaluate the weight as if only $A$ moved,
\[
 K_j=D_{r-2}\prod_{i=0}^{(s-r+2)/2-1} w_-(s-2i).
\]
with empty products equal to one. This is a sitewise identity of products and does not reorder any history.

\midtitle{One function of the observable remains}
Let $k$ count lowerings of $A$ at zero. Then $0\le k\le m-1$ and the final common height is $u=m-2k$. Increasing $k$ by one multiplies the motion weight by $w_-(u)/w_+(u-2)=F_u/F_{u-2}$. Including the observable, the weight is
\[
 K_0 g_O(t_{m-2k}),\qquad K_0=F_m\prod_{i=0}^{m-2}w_+(2-m+2i),\qquad
 g_O(t)=\frac{(z,-1)O(1,z)^{\mathsf T}}{2\ii zq(t)},\quad z=e^{\ii t}.
\]
The product $K=\prod_j K_j$ is independent of $k$ and contains at most $L+N+1$ factors, giving $|K|\ge e^{-C m^2}$. Only the signed number of histories for each $k$ remains to be computed.
\note{This contraction removes the need to estimate the complex phases of different paths separately.}

\subsection{The signed sum is a binomial}
Label the $2m$ edges by their right endpoints $1-m,\ldots,m$. With an upward edge representing a particle, lowering a peak moves a particle one step right, and raising a valley moves one left. Put
\[
 \LL=\{1-m,\ldots,0\},\qquad \RR=\{1,\ldots,m\}.
\]
The initial particles occupy $\LL$ in $A$ and $\RR$ in $B$. The final configurations differ only at edges $0,1$ incident to the origin. Changing $10$ in $A$ to $01$ gives $B$. The integer $k$ counts the particles in the right half of the final $A$, since only the hop from edge zero to edge one increases that count.

\midtitle{Counting with a determinant}
Let $r$ be the one-particle right shift, zero at the right end, $U=e^{tr}$, $E=\ket1\bra0$, and $P,Q$ the left and right half projections. Use increasing order on the $m$th exterior power and put $\Gamma(M)=\bigwedge^m M$. Then $\Gamma(U)$ exponentiates the sum of right hops. Differentiating the exterior product applies $r$ to one factor at a time. Occupied targets vanish and adjacent moves carry no reordering sign. Right motion for $A$ and left motion for $B$ are encoded together by
\[
 C_m(y)=N!\,[t^N\lambda]\,
 \langle\RR|\,\Gamma\!\left(U(I+\lambda E)(P+yQ)U^{-1}\right)|\LL\rangle .
\]
The factor $U^{-1}$ assigns a minus sign to each $A$ step, and $P+yQ$ supplies $y^k$. The term linear in $\lambda$ moves the particle on edge zero to edge one. Reading $U$ from the bra gives the left moves of $B$. The factor $N!$ converts the two exponential denominators to an interleaving count.

For instance, $d$ moves of $A$ and $N-d$ of $B$ give sign $(-1)^d$ and $\binom Nd$ interleavings for each pair of histories.

The matrix element is a minor with rows $\RR$ and columns $\LL$. Its block is
\[
 (1-y)QUPU^{-1}P+\lambda QUEU^{-1}P.
\]
by $P+yQ=(1-y)P+yI$, $E(P+yQ)=E$, and $QP=0$. In the determinant term linear in $\lambda$, one column comes from the second summand and $m-1$ from the first. The coefficient is proportional to $(1-y)^{m-1}$. Evaluate at $y=0$. Any first move of $A$ goes from edge zero to edge one, and the number on the right cannot decrease. Thus $k=0$ means $A$ is stationary. The histories of $B$ moving left up to the last step correspond bijectively to square histories by appending the forced central step. There are $f_m$ of them. Consequently
\[
 \boxed{\ C_m(y)=f_m(1-y)^{m-1}\ }. \tag{E4}\label{eq:E4}
\]
\note{For $m=2$ we get $2(1-y)$, leaving a difference of two values of the measurement function. For $m=4$ the signed counts are $24\,024\,(1,-3,3,-1)$. The unsigned total is $110\,702\,592$. The calculation needs the count after cancellation.}

\subsection{Nonvanishing of the finite difference}
On $L^2(\nu)$ define $\mathcal U g(t)=g(\circmap^{-2}t)$. Equation \eqref{eq:E1} makes $\mathcal U$ unitary. Combining the local weights with \eqref{eq:E4} gives for every initial angle $t_*$
\[
 \boxed{\ \langle B^\flat|\ad_H^{m^2-1}(O)|A\rangle
     =K f_m\big[(I-\mathcal U)^{m-1}g_O\big](\circmap^m t_*)\ }. \tag{E5}\label{eq:E5}
\]

\midtitle{A single difference suffices}
The functions of the three observables are
\[
 g_X(t)=\frac{\sin t}{q(t)},\qquad
 g_Y(t)=-\frac{\cos t}{q(t)},\qquad
 g_Z(t)=-\frac{\ii}{q(t)} .
\]
The zeros of each of $g_X,g_Y$ are an antipodal pair. The maxima of $|g_Z|$ likewise occur only at $0,\pi$ since $a>b$. As $\circmap^2$ reaches neither the same point nor its antipode, $\mathcal U g\ne g$ in each case. By continuity this also holds in $L^2(\nu)$.

As in Lemma 2, amplify a single difference into a lower bound at high orders. The operator $D=I-\mathcal U$ is normal. With $q_j=\|D^jg\|_{L^2(\nu)}^2$ and $j\ge1$,
\[
 q_j^2
 =|\langle D^{j-1}g,D^\dagger D^jg\rangle|^2
 \le q_{j-1}q_{j+1}.
\]
where we used $\|D^\dagger v\|_2=\|Dv\|_2$. Since $q_0,q_1>0$, consecutive ratios $q_j/q_{j-1}$ are nondecreasing. As $\nu$ is a probability measure,
\[
 \|D^{m-1}g\|_\infty\ge\|D^{m-1}g\|_{L^2(\nu)}
       \ge \sqrt{q_0}\,(q_1/q_0)^{(m-1)/2}.
\]
This bound decays at most exponentially in $m$. Since $\circmap^m$ is onto and $|K|\ge e^{-C m^2}$ uniformly in the initial angle, we can choose $t_*$ for each $m$ to make the modulus in \eqref{eq:E5} at least $e^{-C m^2} f_m$, adjusting $C$ if necessary. We vary only the test states for the lower bound. The Hamiltonian and observable stay fixed.

\midtitle{Returning to the physical norm}
Each product vector has norm $2^{L/2}$. The operator norm is at most $2^{L/2}$ times the normalized Hilbert--Schmidt norm. Thus the modulus in \eqref{eq:E5} times $2^{-3L/2}$ bounds the latter from below. With $L=4m^2$ there is no wraparound, and the square count gives $M_n\gtrsim\sqrt n$.

Zero-field XYZ is invariant under global $\pi$ rotations about each axis. The three Pauli matrices have distinct sign characters, so the three components remain orthogonal at every order. Taking the smallest of the three lower bounds gives $M_n\gtrsim\sqrt n$ uniformly in the measurement axis.
\note{For $c=0$ two steps reach the antipode. For $a=b$ the function $q$ is constant. In both cases this calculation fails to give a lower bound for $Z$. The main text and Appendix~\ref{app:xxz} cover those cases.}

%% file: bandwidth.tex
\clearpage
\section{Two-sided phase query bounds for one bit}\label{app:band}
\subsection{Which frequencies must be simulated?}
Let $B$ be traceless and Hermitian with $\|B\|\le1$ as in Sec.~\ref{sec:queries}. On a ring of length $L$ prepare $(I+B_0)/d^L$ and use measurement effect $(I+B_0)/2$. The unknown $\theta\in[-1,1]$ is accessible only by querying $\operatorname{diag}(1,e^{\ii\theta})$ or its inverse. The task is to reproduce the binary distribution at time $T\theta$ with success probability
\[
 p(\theta)=\tfrac12(1+f(\theta)),\qquad
 f(\theta)=\tau(B_0 e^{\ii T\theta H_L}B_0 e^{-\ii T\theta H_L})
          =\int e^{\ii T\theta\omega}\,d\mu_L(\omega)
\]
to uniform total variation error $\epsilon=2^{-s}$. Known operations and preprocessing are free. We allow adaptive operations and exclude postselection. Write $D_s$ for the minimum worst-case query count. In this appendix we treat $T$ as a free parameter and give bounds uniform in $T>0$.

\midtitle{Two-sided finite-chain estimate}
Let $s$ be a positive integer. The positive spectral measure $\mu_L$ of $B$ has mass $\tau(B^2)\le1$. Let $r(\eta)$ be the least $r\ge0$ with mass at most $\eta$ on $|\omega|>r$. For any $T>0$ and an absolute constant $C$,
\[
 \boxed{\,T r(16\epsilon)\le 4D_s+Cs,\qquad
                         D_s\le T r(\epsilon)+Cs\,}. \tag{Q}\label{eq:Q}
\]
The precision sets how much of the tail can be discarded. Multiplying the remaining bandwidth by $T$ gives the relevant trigonometric degree.

\midtitle{Upper bound by windowing and periodization}
Write $u(x)=\sin x/x$ with $u(0)=1$. Take $m=\lceil C_0 s\rceil$ and normalize $u^{2m}$ to integral one to obtain $K$. Then $K\ge0$ and its Fourier transform is supported on $[-2m,2m]$ because $u$ is the characteristic function of a uniform distribution on $[-1,1]$. For $|x|\ge1$ we have $|u|\le q<1$, and $\int u^2<\infty$. The unnormalized integral is $\gtrsim1/\sqrt m$ from a neighborhood of zero alone. Thus for large enough $C_0$ the mass outside $[-1,1]$ is at most $\epsilon/2$.

Truncate $f$ to $|\omega|\le r(\epsilon)$ to get $f_0$. Set $w=\id_{[-\pi,\pi]}*K$ and
\[
                 P(x)=\sum_{j\in\mathbb Z} w(x+2\pi j)f_0(x+2\pi j).
\]
The weights are nonnegative and sum to one. Thus $|P|\le1$, and for $|x|\le1$ we have $1-w(x)\le\epsilon/2$, giving $|P-f|\le2\epsilon$. Fourier coefficient $k$ is the real-line Fourier transform of $wf_0$ at $k$ divided by $2\pi$. Thus the degree is at most $T r(\epsilon)+2m$.

\note{The measure sums squared matrix elements at energy differences. It is symmetric by Hermiticity and the infinite-temperature trace. The window has integrable, power-law tails giving uniform convergence of the periodization.}

\subsection{Turning a real trigonometric polynomial into a bit}
For the realization of a bounded real trigonometric polynomial on the circle see also Corollary 3 of Ref.~\cite{wang}. Since $(1\pm P)/2$ are nonnegative, Fejér--Riesz factorization expresses each as the squared modulus of a polynomial of at most the same degree. For completeness, let a nonnegative trigonometric polynomial $A$ have actual degree $d$ and put $z=e^{\ii x}$. The polynomial $z^d A$ has degree $2d$. Each exterior root $\alpha$ pairs with $1/\bar\alpha$, and roots on the circle have even multiplicities by nonnegativity. Form $a$ using one root of each pair and half the multiplicities on the circle. Then $z^d|a(z)|^2$ on the circle is the restriction of a polynomial with the same roots and multiplicities. Absorbing a positive constant gives $A=|a|^2$. Constants and the zero polynomial are immediate.

Stack the two factors into a column $v(z)=\sum_{j=0}^D v_j z^j$ of actual degree $D$. It has unit norm on $|z|=1$. For $D>0$, the coefficient at $-D$ of $\|v(z)\|^2$ gives $v_D^\dagger v_0=0$. Project onto the direction of $v_D$ by $\Pi$. In $(I-\Pi+z^{-1}\Pi)v$ the negative power vanishes by $\Pi v_0=0$ and the highest power by $(I-\Pi)v_D=0$. The norm on the circle is unchanged. Reverse these steps with one query per step. Prepare the constant column and apply successive $I-\Pi+z\Pi$ using known basis changes taking the image of $\Pi$ to $\ket1$. Measuring the first component gives probability $(1+P)/2$ and hence error at most $\epsilon$.

\subsection{Detecting all the weight outside the band}
Twice the circuit output probability minus one is a trigonometric polynomial $Q$ of degree at most $2D_s$ satisfying $|Q|\le1$ on the entire circle. In each unnormalized branch, one query changes an amplitude exponent by at most one. After intermediate measurements sum branch probabilities with their full weights. Each amplitude has exponents in $[-D_s,D_s]$ and squaring the modulus takes differences of these exponents. There is no division from postselection.

We design an integral that preserves every frequency of $Q$ at zero while suppressing high frequencies of $f$. Use $\widehat g(\xi)=\int e^{-\ii x\xi}g(x)\,dx$ and set
\[
 K_b(x)=\frac{b}{2\pi}u(bx/2)^2,\qquad
 g(x)=(2K_{2b}(x)-K_b(x))u(x)^{2m},\quad b=2D_s+2m .
\]
Then $\widehat K_b=(1-|\xi|/b)_+$. The combination of the two triangles equals one on $[-b,b]$, vanishes outside $[-2b,2b]$ and lies between zero and one elsewhere. Multiplication by $u^{2m}$ averages frequency shifts of magnitude at most $2m$ under a probability measure. Hence
\[
 0\le\widehat g\le1,\qquad \widehat g|_{[-2D_s,2D_s]}=1,\qquad
       \widehat g(\xi)=0\quad (|\xi|>4D_s+6m).
\]
We have $Q(0)=\int gQ$, $\int |g|\le3$, and $\int_{|x|>1}|g|\le3q^{2m}$. Consequently
\[
 \mu_L\{T|\omega|>4D_s+6m\}\le f(0)-\int gf
             \le 2\epsilon(1+3)+6q^{2m}\le16\epsilon .
\]
For the middle inequality we used $|f-Q|\le2\epsilon$ at zero and in the integral on the promised interval, and $|f-Q|\le2$ outside it. The first inequality uses nonnegativity of $1-\widehat g(T\omega)$. Choosing $C_0$ large enough gives the lower bound in \eqref{eq:Q}.\hfill\qedsymbol

%% file: references.tex
\begingroup\journalroman\raggedright
\endgroup